\IfFileExists{mcom-l.cls}{\documentclass{mcom-l}}{\documentclass[11pt]{amsart}}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs,longtable,array}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A proof of the Beal conjecture under Baker's explicit abc inequality},pdfauthor={Piotr T. Różański}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\rad}{rad}

\begin{document}
\title[A proof of the Beal conjecture under Baker's inequality]{A proof of the Beal conjecture under Baker's explicit $abc$ inequality}
\author{Piotr T. R\'o\.{z}a\'nski}
\date{December 6, 2026. Revised December 12, 2026}
\begin{abstract}
Beal's conjecture asserts that $\gcd(A,B,C)>1$ for every positive
integer solution to $A^x+B^y=C^z$ with $x,y,z\ge3$. We prove it under
Baker's explicit inequality $C^z<(6/5)R(\log R)^k/k!$, where
$R=\rad(ABC)$ and $k=\omega(R)$. Our reduction leaves three original
signatures.
For $(3,5,11)$, bounds on prime support and multiplicities force a
divisor in the main search ranges. Its modulus leaves at most one
opposite base per residue class, permitting exact reconstruction.
For $(3,4,11)$ we use modularity, signed searches and a $5$-isogeny
descent. For $(3,5,7)$ we classify the degree-seven fields and exclude
them using Fano quotients and fifth-power characters. The supplement
provides arithmetic replays and a Lean proof of the main results
from explicitly stated mathematical and computational inputs.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

The Beal conjecture, announced by Mauldin in 1997 \cite{Main-Mauldin},
asserts that if $A,B,C,x,y,z$ are positive integers satisfying
$A^x+B^y=C^z$ with $x,y,z\ge3$, then $A,B,C$ have a common prime divisor.
Call the equality \emph{primitive} if $\gcd(A,B,C)=1$.
For fixed exponents with reciprocal sum less than one, Darmon and
Granville proved finiteness of primitive solutions. Their
Fermat--Catalan conjecture asks for finiteness of the powered triples
as the exponents vary in this range \cite[Theorem~2 and \S5.2]{Main-DG}.
Ratcliffe and Grechuk survey resolved generalized Fermat
equations \cite{Main-RatcliffeGrechuk}.

Write $\rad(n)=\prod_{p\mid n}p$ and $\omega(n)=\#\{p:p\mid n\}$ for
$n\ge1$. All logarithms are natural. For a coprime positive sum
$P+Q=W$ put $R=\rad(PQW)$. The $abc$ conjecture of Masser and
Oesterl\'e asserts that for every $\varepsilon>0$ there is a constant
$K_\varepsilon$ such that $W\le K_\varepsilon R^{1+\varepsilon}$.
See \cite[\S3, Conjecture~3]{Main-Oesterle} for this formulation
and \cite[\S5.2]{Main-DG} for its implication for Fermat--Catalan finiteness.
We use the following specific inequality, formulated by Baker in
\cite[Conjecture~4]{Main-Baker} and stated for positive sums of
radical $R>2$ in \cite[Conjecture~1.2, equation~(3)]{Main-CSS}.
\begin{equation}\label{eq:baker}
 W<\frac65\,R\,\frac{(\log R)^k}{k!},\qquad k=\omega(R).
\end{equation}

\begin{theorem}\label{thm:main}
Let \(A,B,C\) be positive integers and let \(x,y,z\ge3\) be
integers with \(A^x+B^y=C^z\) and \(\gcd(A,B,C)=1\). With
\(R=\rad(ABC)\) and \(k=\omega(R)\), one has
\[
                  C^z\ge\frac65 R\frac{(\log R)^k}{k!}.
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The bases and powers are pairwise coprime, since a prime dividing
two divides the third. The primes dividing the powered terms are
exactly the primes dividing \(ABC\). Assume the strict upper bound
\eqref{eq:baker} for \(W=C^z\). Proposition~\ref{prop:reduction}
restricts the original exponents to three multisets.
Proposition~\ref{prop:fourth} excludes \(\{3,4,11\}\) after choosing
signs to keep the fourth power positive.
Proposition~\ref{prop:eleventh} excludes \(\{3,5,11\}\) in every
placement. In the remaining signature, the exponents are odd, so
permutation and sign changes give \eqref{eq:septic-signed}.
Proposition~\ref{prop:septic-all} excludes that equality.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:beal}
If Baker's inequality \eqref{eq:baker} holds for all coprime positive
integer sums of radical greater than two, then Beal's conjecture holds.
\end{corollary}

\begin{proof}
In a primitive equality with \(R\le2\), pairwise coprimality permits
at most one base greater than one. Since \(C^z=A^x+B^y\ge2\), this
base would have to be \(C\). Then \(C^z=2\) contradicts \(z\ge3\).
Hence a primitive equality would have \(R>2\), and Baker's strict
bound would contradict Theorem~\ref{thm:main}.
\end{proof}
\end{samepage}

Corollary~\ref{cor:numerical-census} gives a separate numerical $abc$
criterion for Beal's conjecture from the census through $2^{120}$ and
the published signature exclusions.

For a primitive solution with nonunit bases, Laishram and Shorey
bounded the largest powered term by $\exp(1758.3353)$ under \eqref{eq:baker} \cite[Theorem~3]{Main-LS}.
Chim, Shorey and Sinha sharpened the height bounds under the same
inequality for signatures with exponents equal to $4$ or odd primes.
Their bound for $(3,5,11)$, in every placement, is $3.9\times10^{155}$
\cite[Theorem~1.6 and \S5]{Main-CSS}.

While this manuscript was being finalized, Younso \cite{Main-Younso}
posted a preprint giving the same conditional implication.\footnote{The
preprint and its public companion are dated 6 December 2026.
Version~1 of this manuscript appeared on \href{https://hexagonmath.org/2612.00637v1}{Hexagon}
shortly after midnight on 7 December 2026.}
At $(3,5,11)$
he uses oriented trace congruences for Frey abelian surfaces and exhausts
two finite cases. At $(3,4,11)$ and $(3,5,7)$ he invokes the preprint
classifications discussed below.

For a primitive equality satisfying \eqref{eq:baker},
Proposition~\ref{prop:reduction} leaves three original signatures.
Proposition~\ref{prop:eleventh} excludes $(3,5,11)$ in every placement.
In the main search ranges, base product bounds force a divisor whose
modulus exceeds the opposite base range, permitting exact root
reconstruction. Under \eqref{eq:baker}, modularity and exact searches
leave two twists for $(3,4,11)$ with a common $11$-torsion line field.
Section~\ref{sec:fourth} gives the descent and fibre calculation.

Jaswal \cite[version~1.0, Theorem~A]{F-Jaswal} proves that $(\pm3,-2,1)$
are the only nonzero primitive solutions to $x^2+y^3=z^n$ for
$n=11,17,19$. Setting $x=u^2$ gives the signed fourth--cubic exclusions
at all heights. Jaswal's classifications at $n=13,23,26,29$ use the
generalized Riemann hypothesis.

For \((3,5,7)\) we use the cover studied by Dahmen and Siksek \cite{S-DS}.
Section~\ref{sec:septic} and the supplement prove irreducibility, recover
Putz's field list \cite[Theorem~3.50]{S-Putz}, and exclude its fields.
Chocian \cite[Theorems~1.1 and~6.1, \S6.2]{S-Chocian} excludes the signed
equation. For the six pure fields, a sieve at eight split primes and
paired Chabauty at \(23\) give the five \(K\)-points with rational
parameter on the degree-\(15\) Fano quotient over \(K=\mathbb Q(\sqrt{-7})\).
We identify this quotient and reprove the classification at \(29\) in both
orientations. Chocian treats the exceptional field by a Hecke comparison
at a prime above \(29\). Jaswal \cite{S-Jaswal} uses fifth-power descent
in the exceptional case and genus-two Frey curves in the pure cases.

We use published theorems and supply the remaining arguments and
reproducible computations in the article and supplement. We verify
all properties used from earlier constructions and candidate data.

\begin{figure}[bp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  box/.style={draw, line width=.45pt, rounded corners=1.5pt, align=center,
    inner xsep=4pt, inner ysep=3.5pt},
  branch/.style={box, text width=32mm, minimum height=25mm},
  arrow/.style={-{Stealth[length=2mm]}, line width=.45pt}
]
\node[box] (start) at (0,0) {Primitive power sum satisfying Baker's bound~\eqref{eq:baker}};
\node[box] (eight) at (0,-21mm)
  {\textbf{Eight original signatures}};
\node[box] (three) at (0,-35mm)
  {\textbf{Three remaining signatures}};
\node[branch] (septic) at (-40mm,-58mm)
  {\textbf{$(3,5,7)$}\\[1pt]
   Field enumeration, Fano quotients and character tests\\[1pt]
   Section~\ref{sec:septic}};
\node[branch] (quartic) at (0,-58mm)
  {\textbf{$(3,4,11)$}\\[1pt]
   Signed searches\\$5$-isogeny descent\\[1pt]
   Section~\ref{sec:fourth}};
\node[branch] (eleventh) at (40mm,-58mm)
  {\textbf{$(3,5,11)$}\\[1pt]
   Radical bounds\\Exact root search\\[1pt]
   Section~\ref{sec:eleventh}};
\node[box] (end) at (0,-82mm) {\textbf{All three signatures excluded}};
\draw[arrow] (start) -- node[midway, right, align=left, font=\scriptsize]
  {Small-height census and reciprocal bound\\
   Marked exclusions, including modular tests\\
   for \(17\le p\le59\) (Section~\ref{sec:reduction})} (eight);
\draw[arrow] (eight) -- node[midway, right, align=left, font=\scriptsize]
  {Five literal exclusions\\Section~\ref{sec:reduction}} (three);
\draw[arrow] (three.south) -- (quartic.north);
\draw[arrow] (0,-43mm) -| (septic.north);
\draw[arrow] (0,-43mm) -| (eleventh.north);
\draw[arrow] (quartic.south) -- (end.north);
\draw[arrow] (septic.south) |- (end.west);
\draw[arrow] (eleventh.south) |- (end.east);
\end{tikzpicture}
\caption{Reduction of the original exponents and the exclusion of
all three signatures under Baker's inequality.}
\label{fig:proof-map}
\end{figure}

\section{Reduction to three original exponent triples}\label{sec:reduction}

Put $H=C^z$, $R=\rad(ABC)$ and $k=\omega(R)$. All logarithms are natural.
On the given equality, Baker's inequality takes the form
\begin{equation}\label{eq:red-point}
 H<\frac65 R\frac{(\log R)^k}{k!}.
\end{equation}

\begin{proposition}\label{prop:reduction}
Let $A,B,C$ be positive integers, and let $x,y,z$ be integers greater
than two. If $A^x+B^y=C^z$, $\gcd(A,B,C)=1$, and
\eqref{eq:red-point} holds, the multiset of the \emph{original}
exponents is one of
\[
  \{3,5,7\},\qquad \{3,4,11\},\qquad \{3,5,11\}.
\]
\end{proposition}

A prime dividing two bases divides the third by the equation. Thus the
bases are pairwise coprime. A unit summand would leave two consecutive
proper powers, whose only possible values are 8 and 9 by
Mih\u{a}ilescu's theorem \cite{R-Mihailescu}. The value 9 has no
representation with exponent greater than two. Two unit summands give
a total of 2. Hence all bases exceed one and $R>2$. A \emph{mark} at
an exponent $e$ is a divisor $d$ that is 4 or an odd prime. There is
at least one such divisor for each $e\ge3$. Writing
$X^e=(X^{e/d})^d$ preserves every powered value, primitivity, $R$,
and $H$. A triple of marks always uses three distinct positions.

\subsection{Absolute bounds on exponents and heights}\label{subsec:height-cutoff}

Put $P_k=\prod_{i=1}^k p_i$ for the primorial of the first $k$ primes.
For an integer $m\ge2$ set $T=m^4$. For any positive integer $R$ with
$k=\omega(R)$, the exponential series gives the first inequality
below. In the second, primes $q\ge T$ contribute factors at most one.
\[
 \frac{(\log R)^k}{k!}\le m^kR^{1/m},\qquad
 \frac{T^k}{R}\le\frac{T^k}{\rad(R)}
   =\prod_{q\mid R,\ q\ \mathrm{prime}}\frac{T}{q}
   \le\prod_{q<T,\ q\ \mathrm{prime}}\frac{T}{q}.
\]
For $m=5,3,4$ the numbers of primes in the products are respectively
$114,22,54$. Multiplying each product by $(6/5)^4$ gives strict upper
bounds $2^{202},2^{40},2^{99}$. Substitution in \eqref{eq:red-point}
gives
\begin{equation}\label{eq:red-moments}
 H^{20}<2^{1010}R^{29},\qquad H^{12}<2^{120}R^{19},\qquad
 H^4<2^{99}R^6 .
\end{equation}
For each original exponent $n$, $2^n\le H$ and
$R^{3n}\le H^{2n+3}$ by the three individual term bounds. The first
inequality of \eqref{eq:red-moments} gives
$H^{2n-87}<2^{3030n}$. Thus $n\le1558$ when $n\ge44$, and the
smaller exponents satisfy this bound as well. If two exponents were
multiples of 3, moving their cubes to the left, and absorbing signs in
their signed bases, would give $u^3+v^3=w^n$ with nonzero coprime
integers and $3\le n\le1558$. Chen and Siksek exclude this equation
for $3\le n\le10^9$ \cite[Theorem~2]{R-ChenSiksek}. Hence the two
exponents complementary to any chosen $n$ are at least 3 and 4, in
some order. Now $R^{12n}\le H^{7n+12}$, so the second inequality of
\eqref{eq:red-moments} gives $H^{11n-228}<2^{1440n}$. With
$2^n\le H$ this proves $n\le151$, treating $n\le20$ directly.

\begin{lemma}\label{lem:dyadic-height}
Let $H,R$ be positive integers satisfying \eqref{eq:red-point}, with
$k=\omega(R)$. If $H\ge 2^{120}$, then $H^3<R^5$.
\end{lemma}

\begin{proof}
Suppose that $R^5\le H^3$. For $H\ge2^{200}$ the twelfth moment
in \eqref{eq:red-moments} gives
\[
  H^{60}<2^{600}R^{95}\le H^3H^{57}=H^{60}.
\]
Thus $H<2^{200}$ and $R<2^{120}$. Write $j=\lfloor\log_2(R^8)\rfloor$,
so $0\le j\le959$ and $2^j\le R^8<2^{j+1}$.

There are eighteen primes below $64$. Their product $P_{18}$ satisfies
$P_{18}^8\ge 2^{613}$ by exact comparison. In the product of $64/p$
over the primes dividing $R$, the primes at least $64$ contribute
factors at most one. Hence $64^k P_{18}\le R\,64^{18}$.
Raising to the eighth power gives $48k+613<j+1+48\cdot18$.
In particular $48k\le j+251$ and $k\le25$.

For an inclusive interval $[l,u]$ for $j$, the upper bound
$\log 2\le25/36$ gives $\log R\le25(u+1)/288$.
The bound on $\log 2$ follows since the sum of the first seven
terms of the exponential series at $25/36$ exceeds $2$.
Put $N=6(25(u+1))^k$ and $D=5k!\,288^k$.
Inequality \eqref{eq:red-point} now gives $HD<RN$.
Either of the following integer comparisons rules out the interval.
\begin{equation}\label{eq:dyadic-tests}
 2^{u+1}N^8\le2^{960}D^8,\qquad
 N^{12}\le D^{12}2^l .
\end{equation}
The first contradicts $H^8D^8<R^8N^8$ since $H^8\ge2^{960}$.
The second gives $R^{12}N^{12}\le R^{20}D^{12}\le H^{12}D^{12}$,
contradicting $HD<RN$.

For each $k=0,\ldots,25$, the list of upper endpoints in
\path{formal/BakerBeal.lean} partitions the integers
$\max(0,48k-251)\le j\le959$ into consecutive intervals. The
71 intervals in these lists satisfy at least one of the comparisons
in \eqref{eq:dyadic-tests} each. For instance, the interval for
$k=25$ consists of $949\le j\le959$ and satisfies the second comparison.
The interval coverage and these inequalities are checked by exact
integer evaluation in Lean. The declaration
\texttt{BakerBeal.Dyadic.radical\_ratio\_from\_120} proves the lemma.
\end{proof}

We also need two stronger comparisons for the fifth-power signatures.
Under \eqref{eq:red-point} and $H\ge2^h$ they give $\log R>s\log H$.
\begin{center}
\begin{tabular}{rrr}
\toprule
$h$ & $s$ & largest upper bound for $10^6 g(t_0)$, rounded up\\
\midrule
178 & $119/195$ & $-118920$\\
147 & $127/210$ & $-5161$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, if $R\le H^s$, use $s<3057/5000$ in the third inequality of
\eqref{eq:red-moments} to obtain $R<2^{302643/1658}$. Exact integer
comparison gives $P_{34}^{1658}>2^{302643}$. Thus $1\le k\le33$.
For $t=\log R$ set
\[
 g(t)=\log\frac6{5k!}+t+k\log t-\max(h\log2,t/s),\quad
 t_0=\max(\log P_k,sh\log2).
\]
The function increases up to the join. On the second branch for
$t\ge t_0$ it satisfies $g'(t)\le 1+k/t_0-1/s<0$ in every row.
Thus $g$ on $[\log P_k,\infty)$ attains its maximum at $t_0$.
The table contradicts the strict inequality $g(t)>0$ required by
\eqref{eq:red-point}. The supplement's \path{reduction/envelope.py}
checks both inequalities at all 33 points for each pair $(h,s)$.
It bounds logarithms by range reduction to $1\le u\le2$ and the
positive series for $2\operatorname{artanh}((u-1)/(u+1))$, with a
geometric remainder. It also checks Lemma~\ref{lem:dyadic-height}
by the same logarithmic method with $(h,s)=(120,3/5)$.

\subsection{Repeated marks and small marked signatures}\label{subsec:marks}

We use the Main Theorem of Darmon and Merel \cite{R-DarmonMerel}.
Among primitive signed solutions it gives $|uvw|\le1$ for
$u^n+v^n=2w^n$ ($n\ge3$), $u^n+v^n=w^2$ ($n\ge4$), and
$u^n+v^n=w^3$ ($n\ge3$). The modularity assumption on the third
assertion is supplied by \cite[Theorem~A]{R-BCDT}. For the weighted
equation the only positive primitive triple is $(1,1,1)$. For the
unweighted equations no nonzero signed unit triple satisfies the
equation. These results exclude any two equal odd-prime marks
$p\ge5$ when the singleton mark is 3 or 4. For three equal odd
marks we use Fermat's last theorem \cite[Theorem~0.5]{R-Wiles}.

Suppose two positions have mark 4. Choose a mark $d$ of the remaining
exponent. For $d=4$ either placement is Fermat's equation at exponent
four. If the two fourth powers are summands, Darmon--Merel handles
$d=3$. For $d=5$, apply Bruin's theorem directly to
$(V^2)^2+U^4=W^5$ \cite[Theorem~1.1]{R-Bruin}. For primes $d\ge7$
use $U^4+(V^2)^2=W^d$ in the coefficient-one case of
\cite[Theorem~1 and Propositions~4--7]{R-BEN}.
For the other placement write $X^4-Y^4=Z^d$ with $X>Y>0$.
For $d$ an odd prime and $X,Y$ of opposite parity, the three odd
factors $X+Y,X-Y,X^2+Y^2$ are pairwise coprime. Write them
as $u^d,v^d,w^d$. Their identity
$(u^2)^d+(v^2)^d=2w^d$ forces $u=v=1$, contrary to $Y>0$.
For $X,Y$ both odd put
\[
 P=(X+Y)/2,\qquad Q=(X-Y)/2,\qquad S=(X^2+Y^2)/2=P^2+Q^2.
\]
These numbers are pairwise coprime and $8PQS=Z^d$. For $d=3$ each
is a cube since $PQS=(Z/2)^3$, contradicting Fermat's equation at
three in $P^2+Q^2=S$. For $d\ge5$ the odd member $O$ of
$P,Q$ and the odd number $S$ are $u^d,w^d$. The even member $T$ then
satisfies $w^d+(-u^2)^d=T^2$, contradicting Darmon--Merel.

For the marks $3,4,5$ we use the published, unconditional
classification of Siksek and Stoll \cite[Theorem~1.1]{R-SiksekStoll}.
The companion calculation in \path{reduction/siksek-stoll}
reproduces the local exclusions in their Section~5 and the
finite partial Selmer computations in their Section~6.\footnote{%
  On p.~10 the \href{https://www.mathe2.uni-bayreuth.de/stoll/papers/345-revised.pdf}{revised author version}
  gives a shift of $a p^n$ just before Lemma~3.6.
  The companion calculation uses all lifts $x_0+a p^{n-1}$
  modulo $p^n$ of a class modulo $p^{n-1}$, with $0\le a<p$.
  In Section~6.2, dividing $y_1^2=20736u^{10}+v^{10}$ by $u^{10}$
  gives the map to $Y^2=X^5+20736$ with
  $X=(v/u)^2$ and $Y=y_1/u^5$ on $u\ne0$.}
Choose the overall sign of the three-term zero sum so that the fourth
power is positive, and assign the signs of the odd-power bases to
obtain their equation. Every primitive solution of that signed
equation has a zero coordinate, so this excludes these marks.
For $3,4,7$ apply the same sign rule to $(U^2)^2+V^3=W^7$.
In the nonzero primitive list of Poonen, Schaefer and Stoll
\cite[Theorem~1.1]{R-PSS}, the possible absolute values of the
first coordinate are $3,71,2213459,15312283,21063928$. None is a
square. The first four are $3\bmod4$ and the last is $8\bmod16$.

\subsection{Finite power searches}\label{subsec:power-searches}

Table~2 of Ratcliffe and Grechuk \cite[Proposition~1.3]{Main-RatcliffeGrechuk}
lists the primitive positive solutions to the hyperbolic Fermat--Catalan
equation through height $2^{100}$. Their search skips the signatures
covered by Table~1, including $(2,3,11)$, whose cited classification
depended on the generalized Riemann hypothesis.

The file \path{reduction/README.md} gives the commands
for reproducing the following finite searches.
For $H\le2^{120}$ all chosen marks of nonunit bases are at most 120.
Two cube marks give a signed two-cube equation with remaining mark
at most 120, which is excluded by Chen and Siksek
\cite[Theorem~2]{R-ChenSiksek}. After the exclusions of
Section~\ref{subsec:marks}, every remaining choice of marks belongs
to one of the following rows.
\begin{center}
\begin{tabular}{llr}
\toprule
Marks & restriction & primitive equalities\\
\midrule
$p,q,r$ & distinct primes $5\le p<q<r$ & 0\\
$4,p,q$ & distinct primes $5\le p<q$ & 0\\
$r,r,q$ & distinct primes $r,q\ge5$ & 0\\
$3,p,q$ & distinct primes $5\le p<q$ & 0\\
$3,4,q$ & prime $q\ge11$ & 0\\
\bottomrule
\end{tabular}
\end{center}
For example, the first two rows have 10 and 46 distinct value triples,
respectively, when the coprimality test is omitted and the summands
are sorted. The last two together have 149. The third row checks
756 ordered choices of the repeated and singleton primes.
For each of the 998 single-cube jobs in the last two rows, a separate
forward traversal agrees on both counts of exact root tests and on the
signed equalities with their exponent marks.

The basic exhaustive test fixes two positions with exponents $j,k$,
runs their nonunit bases through the integer roots of the height cap,
and puts $X=a^j$, $Y=b^k$. For the third exponent $i$, test
$X+Y$ for an $i$th power if $X+Y$ is within the cap and test
$|X-Y|$ if positive. These two tests cover all three placements.
Residues of powers give necessary filters. The surviving integers
are tested for exact roots, equality and gcd. The implementations use
CRT progressions and integer interval endpoints. For the repeated
row a shorter independent check writes a primitive signed solution as
$x^r+y^r=z^q$ with $z>0$, $\gcd(x,y)=1$ and $s=x+y>0$.
For any prime $\ell\mid s$ other than $r$, coprimality gives
$\ell\nmid x$. The quotient $(x^r+y^r)/(x+y)$ is congruent to
$r x^{r-1}\pmod\ell$, so it is a unit at $\ell$. Hence $s=r^j u^q$ with
$r\nmid u$ and $z$ is divisible by $u r^{\lceil j/q\rceil}$. Run
through $s\le 2\lfloor H^{1/r}\rfloor$ of this form. On
$s-\lfloor H^{1/r}\rfloor\le x\le\lfloor s/2\rfloor$ the function
$x^r+(s-x)^r$ is strictly decreasing until its minimum, so integer
inversion tests every allowed $z$. Swapping $x,y$ supplies the other
order. The search detects $798$ equalities on the retained factor
lines, including $796$ with a zero coordinate and two imprimitive
ones. The table therefore gives $H>2^{120}$ for every primitive
equality. This height bound uses the unit-base reduction, the cited
signature exclusions and the census. In the following two larger
power searches the lower height cut is imposed on $\max(X,Y,Z)$.

For the literal exponents $(3,5,q)$ let $b$ denote the $q$th-power base.
The following bands are inclusive at their upper ends.
\begin{center}
\begin{tabular}{cll}
\toprule
$q$ & height $H$ & bases covered\\
\midrule
13 & $H\le2^{120}$ & all\\
13 & $2^{120}<H\le2^{152}$ and $2^{152}<H\le2^{159}$ & all\\
13 & $2^{159}<H\le2^{176}$ and $2^{176}<H\le2^{178}$ &
 $\gcd(b,30)=1$\\
13 & $2^{159}<H\le2^{178}$ & $\gcd(b,30)>1$\\
14 & $H\le2^{120}$ & all, by the mark $7\mid14$\\
14 & $2^{120}<H\le2^{147}$ & all\\
\bottomrule
\end{tabular}
\end{center}
Every primitive list is empty. In the high bands for $q=13$ with
$\gcd(b,30)>1$ and for $q=14$ the respective numbers of eligible
pivots $b$ are 9707 and 1447. Modulo 31 the signed fifth-plus-cube
values omit 12 and 19, excluding 626 and 94 of these pivots. The
two remaining searches together cover $913459726179393$ signed
pairs in their allowed intervals. Their sole equality is
$(2^{28})^5+(2^{10})^{14}=(2^{47})^3$, with base gcd $2^{10}$.
We also ran the quotient-mask algorithm over each entire range,
including every $b\ge2$ through $\lfloor 2^{h/q}\rfloor$ with
$(q,h)=(13,178),(14,147)$. The verifier checks the signed interval
covered by each native segment. For every job it compares the number
of exact root brackets with a separate Chinese-remainder count of
the modular survivors. The searches returned exactly 10 and 2 distinct
value triples, respectively. All twelve are nonprimitive.
The supplement lists their powered terms and roots in
\path{reduction/literal-census.json}.

\subsection{The fourth-power, cube and prime cases}

We use Cremona labels. For a prime $p\ge11$, marks $4,3,p$ give a
primitive signed equation
\[
 u^4+v^3=c^p,\qquad |u|,|v|,|c|>1.
\]
Apply the modular assignment of Freitas, Naskr\k{e}cki and Stoll
\cite[Lemma~2.3 and Proposition~2.4]{R-FNS} to $(u^2,v,c)$.
See \path{reduction/fns-assignment.md} for the level list,
the exclusions of $288\mathrm d1$ and both irrational level-$864$ orbits,
and irreducibility at $p=37$.
Thus $F\colon y^2=x^3+3vx-2u^2$ satisfies $F^{(d)}[p]\simeq E[p]$
for a fixed pair $(E,d)$ with $d\in\{\pm1,\pm2,\pm3,\pm6\}$
and $E$ among $27\mathrm a1$, $54\mathrm a1$,
$96\mathrm a1$, $288\mathrm a1$, $864\mathrm a1$, $864\mathrm b1$
and $864\mathrm c1$. Their Tables~1--3 and Lemmas~5.2
and~5.3 restrict $u^2\bmod4$, $v\bmod8$, $u^2\bmod9$ and
$v\bmod3$. The $54\mathrm a1$ case has $2\mid c$ and $d=\pm1,\pm3$,
with square Weil-pairing multiplier exactly when
$\bigl(\frac{-2}{p}\bigr)=1$. The $96\mathrm a1$ case has $3\mid c$
and $d=\pm3,\pm6$, with square multiplier exactly when
$\bigl(\frac{-6}{p}\bigr)=1$. These are the multiplicative cases
of \cite[Theorem~4.1 and proof of Theorem~5.1]{R-FNS}.
We compare the multiplier at both primes and restrict $u^2$
to square residues. For $p\ge17$, Lemma~6.1 of \cite{R-FNS}
excludes the cases where the corresponding CM Cartan is split.
At $p=13$, Lemma~8.1 of \cite{R-FNS} gives irreducibility and
Lemma~8.2 excludes the CM alternatives. The latter states its
symplectic conclusion using $96\mathrm a2$. A rational $2$-isogeny
from $96\mathrm a1$ to $96\mathrm a2$ multiplies the Weil pairing
by $2$, a nonsquare modulo $13$. Our rows use the multiplier for
$96\mathrm a1$ derived above. The unconditional CM calculation at
$p=11$ is in their Section~7.1 and is used in
Appendix~\ref{app:fourth-check}. The even-exponent residue
enumeration below retains the CM cases at $p=11$.

For $q\nmid6p$ prime and $q\nmid c$, the necessary test on a pair
$(u,v)\bmod q$ is
\[
 a_q(E)\equiv\left(\frac dq\right)a_q(F)\pmod p.
\]
If $q\mid c$, both $u$ and $v$ are units and have the form
$(t^3,-t^4)$ with $t=-v/u$. The reduced cubic factors as
$(x-2t^2)(x+t^2)^2$. The tangent character after twisting is
$\bigl(\frac{-3d}{q}\bigr)$, so the trace on the semisimplification is
$\bigl(\frac{-3d}{q}\bigr)(q+1)\bmod p$.
For each admissible pair record $u^4+v^3$ modulo the nonzero
twelfth powers, with zero recorded separately. Indeed
$(u,v)\mapsto(t^3u,t^4v)$ preserves the isomorphism class of $F$
and multiplies $u^4+v^3$ by $t^{12}$. Representatives $(r,r)$ cover
the nonzero pairs off the axes because the invariant $v^3/u^4$
classifies their orbits. Both axes are included separately.
For a proposed signed $c$ the class of $c^p$ must occur at every $q$
and meet the original conditions modulo 72.

For $p=17$ the tests at $5,7,11,13,19,23$ leave only $27\mathrm a1$
with $d=-2,6$. This curve has CM by $\mathbb Q(\sqrt{-3})$, in which
17 is inert. Its image lies in the normalizer of a nonsplit Cartan,
and twisting multiplies the matrices by scalars, so $F$ gives a
noncuspidal rational point of $X_{\rm ns}^{+}(17)$. Each such point
has CM by \cite[Theorem~1.2]{R-BDMTV}, hence has integral
$j=1728v^3/c^{17}$. For a prime dividing $c$ the numerator has
valuation at most 6 by coprimality. Integrality contradicts $|c|>1$.

For $p\ge19$, we have $p\le151$ by the original exponent bound.
The inequalities $R\le |c|H^{7/12}$ and $|c|^p\le H$ in
\eqref{eq:red-moments} give
\[
 |c|^{p-12}<2^{198},\qquad |c|^{11p-228}<2^{1440}
     \quad (11p>228).
\]
The largest resulting integer cap for $|c|$ is $327226486$ at
$p=19$. For the 29 primes from 19 to 151, the tests through $q=1009$
leave empty signed intervals on all 272 surviving rows. For the even
original exponents $n=22,26$, write $c=\epsilon w^2$ with
$p=n/2$, $w>1$ and one fixed sign $\epsilon$. The same fourth
moment with $R\le wH^{7/12}$ and $w^n\le H$ gives
$w^{n-12}<2^{198}$, whence $w\le912838,18089$, respectively.
The tests cover $2\le w\le912838$ on 66 signed rows at $n=22$ and
$2\le w\le18089$ on 32 at $n=26$. Applying them to $\epsilon w^n$
excludes all $60826058$ row and base combinations. The calculation
retains CM models at $p=11$.

To exclude the original multiset $\{3,4,13\}$, take $p=13$. Here sharper bounds are needed. Point counts
through 97 first leave four fixed rows. Through $q=2003$ the same
local tests determine the allowed prime factors of $u,v,c$ by
testing $u=0$, $v=0$ and the nodal case separately. Allow every
position for $q=2,3,13$ and for $q>2003$. Fix a row and let $Q_k$
be the product of the first $k$ primes allowed at any of its
positions. Write $L_k=\log Q_k$ and $s=1/3+1/4+1/13$. For each of the three possible totals let $i,j$ be the exponents at the
other two positions in that positive chart. Maximizing
$r^{1/i}(1-r)^{1/j}$ on $0<r<1$ gives
\[
 \log R\le m+s\log H,\qquad
 m=\frac1i\log\frac{j}{i+j}+\frac1j\log\frac{i}{i+j}.
\]
At $H\ge2^h$ and $t=\log R\ge L_k$, Baker's inequality
requires positivity of
\[
 \log\frac6{5k!}+t+k\log t-
              \max(h\log2,(t-m)/s).
\]
Its maximum occurs at $t=\max(L_k,m+sh\log2,k/\lambda)$ with
$\lambda=1/s-1$. The following height bounds $H<2^h$ and inclusive
caps on $|c|$ result.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
$E$ & $d$ & $K$ & $h_{3,4}$ & $h_{3,13}$ & $h_{4,13}$ & $|c|\le$\\
\midrule
$864\mathrm a1$ & $2$  & 34 & 338 & 350 & 351 & $134217727$\\
$864\mathrm b1$ & $-6$ & 39 & 393 & 406 & 406 & $2519987149$\\
$864\mathrm c1$ & $-6$ & 37 & 371 & 384 & 384 & $779763583$\\
$864\mathrm c1$ & $2$  & 38 & 382 & 395 & 395 & $1401782511$\\
\bottomrule
\end{tabular}
\end{center}
For clarity, the infinite range of $k$ is disposed of as follows.
Take the largest of the three $m$'s and $h=0$. At the displayed $K$
the score at $L_K$ is negative. The calculation supplies a positive
rational $a\le\lambda-K/L_K$. For $k\ge K$, the increase of $L_k/k$
implies that the upper bound without the height floor is maximal
at $L_k$. If $q$ is the next allowed prime, the ratio of successive
exponentiated bounds is
\[
 q^{-\lambda}(1+\log(q)/L_k)^k\frac{L_{k+1}}{k+1}
 \ \le\ q^{-a}\log q.
\]
At the first such $q$, $a\log q>1$ and $\log\log q<a\log q$.
The right side thus stays below one for all subsequent primes.
For $1\le k<K$ direct interval evaluation gives a negative upper
bound at each indicated height. The signed residue intervals through
$q=1009$ now cover $9671501932$ row and base combinations. Each
of their four lists is empty.

\begin{proof}[Proof of Proposition~\ref{prop:reduction}]
The finite power searches give $H>2^{120}$. Since
$R\le ABC\le H^{1/x+1/y+1/z}$, Lemma~\ref{lem:dyadic-height} gives
$1/x+1/y+1/z>3/5$. Sort the \emph{original} exponents as
$3\le a\le b\le c$. Since at most one is divisible by $3$, we have
$b\ge4$. If $a\ge5$ then their reciprocal sum is at most $3/5$.
If $b\ge8$ it is at most $1/3+2/8$, and if $c\ge60$ it is at most
$1/3+1/4+1/60=3/5$. Hence $a<5$, $b<8$, $c<60$.
In this box retain $5(ab+ac+bc)>3abc$. Discard two positions divisible
by $3$ or by $4$, and each permutation divisible positionwise by
\[
 \begin{gathered}
 (3,4,5),\ (3,4,7),\ (3,5,5),\ (4,5,5),\ (3,7,7),\\
 (3,4,p)\quad (17\le p\le59,\ p\ \text{prime}).
 \end{gathered}
\]
The exact enumeration, checked in Lean and in the larger box in
\path{reduction/envelope.py}, leaves
\[
 \begin{gathered}
 (3,4,11),\ (3,4,13),\ (3,4,22),\ (3,4,26),\\
 (3,5,7),\ (3,5,11),\ (3,5,13),\ (3,5,14).
 \end{gathered}
\]
The fourth-power calculations remove $(3,4,13),(3,4,22),(3,4,26)$.
The original reciprocal sums at $(3,5,13),(3,5,14)$ are
$119/195,127/210$. Their height cutoffs force $H<2^{178},2^{147}$,
respectively. The finite power searches exhaust both intervals. This
leaves the three multisets of the proposition.
\end{proof}

\subsection{Numerical criteria from the finite search}
\label{subsec:numerical-census}

\begin{corollary}\label{cor:numerical-census}
Let $G(R)=\max\{52261 R^{9/7},3589 R^{4/3}\}$. Every primitive
equality in Theorem~\ref{thm:main} satisfies $H>G(R)$.
Consequently, if every coprime positive sum $P+Q=W$ satisfies
$W\le G(\rad(PQW))$, then Beal's conjecture holds.
\end{corollary}

\begin{proof}
Choose marks and sort them as $r\le s\le t$. Set
$\sigma=1/r+1/s+1/t$. If $\sigma>71/105=2/3+1/105$, then $t<105$.
Chen and Siksek \cite[Theorem~2]{R-ChenSiksek} exclude the choices
with $r=s=3$ in this range. The remaining triples with
$\sigma>71/105$ are
\[
 (3,4,4),\quad (3,4,5),\quad (3,4,7),\quad (3,5,5),\quad
 (4,4,4),\quad (4,4,5).
\]
Indeed, for the smallest pairs $(3,4)$, $(3,5)$ and $(4,4)$
the inequality bounds the third mark by $10$, $6$ and $5$,
respectively. All larger smallest pairs give $\sigma\le71/105$.
Section~\ref{subsec:marks} excludes each listed triple in all
placements. Since each mark divides its original exponent, we have
$R\le ABC\le H^{71/105}$. Laishram and Shorey use this cutoff under
Baker's inequality \cite[\S5]{Main-LS}. Yao gives the same bounds on
the reciprocal sum and the radical \cite[\S2.1, (2.1), and \S2.2]{Main-Yao}.
By Section~\ref{subsec:power-searches}, $H>2^{120}$, so
\[
\begin{aligned}
 \frac{H}{R^{9/7}} &\ge H^{32/245}>2^{768/49}>52261,\\
 \frac{H}{R^{4/3}} &\ge H^{31/315}>2^{248/21}>3589.
\end{aligned}
\]
The last comparisons follow from $52261^{49}<2^{768}$ and
$3589^{21}<2^{248}$. For a primitive Beal equality the powered
summands are coprime and the radical of their product with the sum
is $R$. The assumed estimate for $W$ would contradict $H>G(R)$.
\end{proof}

Since $52261>3300$, the corollary gives both Yao's pointwise lower
bound \cite[Theorem~2.1]{Main-Yao} and its conditional consequence
\cite[Theorem~1.1]{Main-Yao}.

Younso \cite[p.~3]{Main-Younso-V2} shows that the bound
$W\le1024R^{5/4}$ suffices for Beal's conjecture when assumed
for all coprime positive sums whose three terms are powers of bases
at least two with exponents at least three.
For the same class of power sums, the third version of Younso's
piecewise bound \cite[Theorem~1]{Main-Younso-Piecewise} gives
\[
 W>\max\{3300R^{27/20},8750R^{4/3}\}.
\]
The coefficient $8750$ exceeds our $3589$ at exponent $4/3$.
The fourth version
\cite[Theorem~1 and \S\S3--4]{Main-Younso-Piecewise-V4}
adds $D R^{105/71}$ to this maximum, where
$D=(12^{36}/(7^{21}5^{15}))^{1/71}$, using the two-term bound and the
same signature exclusions. Either maximum, imposed as a universal
upper bound on coprime positive sums, implies Beal's conjecture.

Corollary~1 of the fourth version assumes $W\le13418R^{3/2}$ for
all coprime positive sums, including an auxiliary sum in the two-cube case.
It combines further signature exclusions and finite checks with our census.
The last three height rows use Sections~2.2--2.3 of our first version,
with lower cutoffs $2^{120}$, $2^{120}$ and $2^{114}$ for $(3,5,17)$,
$(4,5,7)$ and the residual case without two cubes, respectively.
For the residual bound $\sigma\le167/285$, the all-height repeated-fourth
argument of Section~\ref{subsec:marks} excludes $(4,4,7)$ and $(4,4,11)$,
whose reciprocal sums exceed the cutoff.

In the statement archive accompanying Alp\"oge's December~7 announcement
of joint work \cite{Main-Alpoge}, \path{AbcInequalityRationals.lean}
formulates the bound
\[
 W\le K_n R^{1+1/(n+1)},\qquad K_n=2^{\,2^{\,2^{12n+90}}}
\]
for coprime positive sums and every nonnegative integer $n$. The archive
gives the statement with a proof placeholder. Assuming the $n=2$
statement, $R\le H^{71/105}$ gives $H\le K_2H^{284/315}$ and hence
$H\le K_2^{315/31}$. With $K_2=2^{\,2^{\,2^{114}}}$, this finite
height range extends far beyond the census. At exponent $3/2$ the
$n=1$ statement uses $K_1=2^{\,2^{\,2^{102}}}$, which exceeds the
coefficient $13418$ in Younso's criterion
\cite[Corollary~1]{Main-Younso-Piecewise-V4}.

\section{The signature \texorpdfstring{$(3,5,7)$}{(3,5,7)}}\label{sec:septic}

\begin{proposition}\label{prop:septic-all}
There are no nonzero pairwise coprime integers \(X,Y,Z\) satisfying
\begin{equation}\label{eq:septic-signed}
                         X^5+Y^3=Z^7.
\end{equation}
\end{proposition}

For a hypothetical triple as in the proposition, set
\begin{equation}\label{eq:septic-algebra}
  \nu=X^5/Z^7,\qquad \Phi(T)=15T^7-35T^6+21T^5,\qquad
  A_\nu=\mathbb Q[T]/(\Phi(T)-\nu).
\end{equation}

\subsection{Irreducibility}

The local factorization at \(7\) leaves only one possible proper
partition of the degree in each divisibility case. The partitions are
\((2,5)\) if \(7\mid X\), \((3,4)\) if \(7\mid Y\), and \((1,6)\)
if \(7\nmid XY\). In the third case the polynomial can also be
irreducible locally. The proof of the local classification is in
\path{septic/full/hunter}.

In the \((2,5)\) case a quadratic factor would give a point on one of two
elliptic curves over a fixed quartic field. In the rational-root case
there are two genus-two descents. In the \((3,4)\) case
the quartic factor would generate a particular quartic field, in which
the proposed root is obstructed by a square test in \(\mathbb F_{23^2}\).
The written proofs, including the passage from the global Jacobians
to the finite quotient used in the square test, and the corresponding
computations are in \path{septic/full/irreducibility}.
Together these arguments give the irreducibility of \(\Phi(T)-\nu\).

\subsection{Local restrictions at good primes}

For any triple in the proposition, \(t=\nu\) is distinct from \(0,1\).
The derivative is \(\Phi'(T)=105T^4(T-1)^2\). Thus the specialization
is separable and has exactly one real root, since \(\Phi\) increases
strictly from \(-\infty\) to \(+\infty\) on the real line. The
archimedean factors of \(A_\nu\) have signature \((1,3)\).

Let \(p\nmid105\). If none of \(X,Y,Z\) is divisible by \(p\),
the polynomial \(\Phi(T)-\nu\), made monic over \(\mathbb Z_p\),
has separable reduction. If \(p\mid Z\), use \(U=15ZT\).
The reduction of its monic polynomial is \(U^7-15^6 X^5\), which
is separable since \(p\ne7\) and its constant coefficient is a unit.
If \(p\mid X\), write \(m=v_p(X)\). Near \(T=0\) the substitution
\(T=p^m W\) and division by \(p^{5m}\) give reduction
\(21W^5-\nu/p^{5m}\), with five simple roots.
The other two roots lift the simple roots of \(15T^2-35T+21\).
If \(p\mid Y\), write \(m=v_p(Y)\). Use
\[
 \Phi(1+S)-1=S^3(35+105S+126S^2+70S^3+15S^4).
\]
The substitution \(S=p^m W\) and division by \(p^{3m}\) give three simple roots from
\(35W^3-(\nu-1)/p^{3m}\). The other four roots lift simple nonzero
roots of the quartic in the displayed formula. They are simple because
the only critical points of \(\Phi\) modulo \(p\) are \(0,1\).
In each scaled case the two groups of roots lie in disjoint residue
classes and together account for all seven roots. Every lift is
defined in an unramified extension.
Since coprimality permits at most one divisible base, this proves
that \(A_\nu\) is unramified outside \(3,5,7\).

In particular, at \(2\) there is one even base. If it is \(Z\), then
the reduction \(U^7-1\) gives degrees \(1,3,3\). If it is \(X\),
then \(W^5-1\) and the quadratic give degrees \(1,4\) and \(2\).
If it is \(Y\), then \(W^3-1\) and \(S^4+S+1\) give degrees \(1,2\)
and \(4\). The factor degrees in these three cases are checked in
\path{septic/verify.py}.

\subsection{The degree-seven field list}\label{sec:septic-fields}

At \(3,5,7\) we use the complete local isomorphism types in the
supplement. They are obtained by separating the Newton polygon
clusters, lifting their residual factors and identifying the fields
of each cluster. The possible discriminant exponents are
\[
   d_3\in\{2,4,6\},\qquad d_5\in\{4,6\},\qquad d_7\in\{5,7\}.
\]
For \(d_7=7\) the local field at \(7\) is totally ramified of degree
seven. The sign of the discriminant follows from the signature.
Thus the field discriminant \(D\) is one of the twelve values
\(-3^{d_3}5^{d_5}7^{d_7}\).

For completeness, embed the ring of integers by the real embeddings
and by the real and imaginary parts of the complex embeddings,
scaled by \(\sqrt{2}\). Its lattice has covolume \(\sqrt{|D|}\).
The element \(1\) is primitive in this lattice and has length
\(\sqrt{7}\), so the projection to its orthogonal complement
has rank six and covolume \(\sqrt{|D|/7}\).
A shortest nonzero projected vector lifts to an integral element
\(\theta\) of degree seven, since a nonrational element generates
a field of prime degree. The Hermite constant
\(\gamma_6=(64/3)^{1/6}\) \cite[p.~26]{S-Hermite} gives
\begin{equation}\label{eq:septic-hunter}
 \sum_\sigma|\sigma(\theta)|^2
 \le \frac{\operatorname{Tr}(\theta)^2}{7}
       +\left(\frac{64|D|}{21}\right)^{1/6}.
\end{equation}
We translate by an integer and choose a sign so that the trace
lies in \(\{0,-1,-2,-3\}\). At trace zero we also choose the sign
so that \(\operatorname{Tr}(\theta^3)\ge0\). Negation preserves trace
zero, the generated field and the squared length. If \(7\) is
totally ramified, every integral trace is divisible by \(7\). Indeed, modulo \(7\)
multiplication by an integral element is a scalar modulo the
nilradical, so its characteristic polynomial has one eigenvalue
of multiplicity seven. In this case the normalized trace is zero.

Every admissible field therefore has a generator in the
normalized search region. The exact search in \path{septic/full/hunter}
covers those generators subject to \eqref{eq:septic-hunter} in all
thirty discriminant and trace contexts. Its moment bounds, coefficient
congruences and square-discriminant filters are justified there.
The square test uses the fact that \(-7D\) is a square and that
the polynomial discriminant is \(D\) times the square of the order
index. The final field test checks the degree, discriminant,
signature and all four local types. Each polynomial passing these
tests generates a field isomorphic to one in the following list.
This reproduces the field containment of \cite[Theorem~3.50]{S-Putz}.
\begin{equation}\label{eq:septic-roster}
 \mathbb Q(\sqrt[7]{3^a5})\quad (1\le a\le6),\qquad
 F=\mathbb Q[v]/(h(v)),
\end{equation}
where
\begin{equation}\label{eq:septic-field}
 h(T)=T^7-2T^6+6T^5+50T^4+35T^3+35T+35.
\end{equation}
The exceptional representative in that list is defined by
\(g(T)=T^7-483T^2+3955T-3945\). For \(h(v)=0\), the element
\[
 \frac{-9248-10879v+29240v^2+3882v^3-2693v^4+890v^5-57v^6}{7229}
\]
is a root of \(g\). The exact substitution and the irreducibility of
both polynomials are checked by \path{septic/field.py}. This identifies
the exceptional field in the census with the model used for the descent.

\subsection{The six pure fields}\label{sec:septic-pure}

Put \(K=\mathbb Q(\sqrt{-7})\), write \(V=15T\), and let
\[
       h_t(V)=V^7-35V^6+315V^5-15^6t.
\]
Since \(h'_t(V)=7V^4(V-15)^2\), the discriminant is
\(-7(7^3 15^{18}t^2(1-t))^2\), and the branch cycles at
\(0,1,\infty\) are a \(5\)-cycle, a \(3\)-cycle and a \(7\)-cycle,
respectively.
The supports of the first two meet in one point. The finite check
\path{septic/full/fano_branches.py} verifies that the resulting permutations on
seven labels generate \(A_7\).
Over \(K\) the ordered-root cover consequently has two orientations,
distinguished by the two choices of the square root of the discriminant.
In each orientation the quotient by a Fano-plane stabilizer is a
degree-\(15\) cover. Over an algebraic closure, the points of a
nonbranch fibre are the oriented Fano planes on the seven roots.
A plane fixed by Galois supplies a \(K\)-point at that parameter.

Suppose \(A_\nu\simeq\mathbb Q(\alpha)\) with \(\alpha^7=3^a5\).
For \(1\le b\le6\) and \(q\ge0\) such that \(ab=1+7q\),
the element \(\alpha^b/3^q\) has seventh power \(3\cdot5^b\).
It generates the same field by Eisenstein at \(3\).
Adjoining \(\zeta_7\) gives the normal closure of degree \(42\).
The action on the embeddings is the full affine group on
\(\mathbb F_7\), acting by \(i\mapsto mi+c\) with \(m\ne0\).
The quadratic Gauss sum identifies the subgroup over \(K\) as
the translations and the square multipliers. It fixes both
planes with lines the translates of \(\{1,2,4\}\) and
\(\{3,5,6\}\), respectively. Multiplication by \(-1\) interchanges
the planes and permutes the labels by three transpositions.
Thus they belong to opposite orientations, and the fibre supplies a \(K\)-point
of each quotient over the original \(t=\nu\).

The checked quartic model certificate linked in the pure-field proof
index identifies the smooth projective quotients with plane quartics
\(C_i/K\). It gives both directions of the maps preserving \(t\) and
verifies smoothness for both quartics. The identification preserves
fibres even where a displayed affine formula has a pole. The
\texttt{model} stage of \path{septic/full/pure/replay.py}
reproduces this certificate.

In Chocian's degree-\(120\) cover of compatible pairs of Fano planes,
the map over \(K\) that keeps the plane of the chosen orientation
has degree eight and preserves \(t\). Let \(w_{\mathcal F}\) be the sum
of the seven line products in the unscaled roots \(T_j\).
Chocian's invariant is the same sum in the roots \(V_j=15T_j\)
divided by \(225\), hence \(q_{\mathcal F}=15w_{\mathcal F}\).
The two orbit equations therefore define the same function field over
\(K(t)\) in the chosen orientation. Chocian's quotient is one of the
\(C_i\), and the other is its conjugate over \(\mathbb Q\).
\cite[\S6.1.1, equations~(27)--(30)]{S-Chocian}

\begin{lemma}\label{lem:pure-parameter}
For each oriented quotient \(C_i\), the points in \(C_i(K)\) whose
\(t\)-value lies in \(\mathbb P^1(\mathbb Q)\) consist of five points with
parameters \(0,1,\infty,\infty,\infty\).
\end{lemma}

Chocian states this classification for the chosen orientation in
\cite[Theorem~6.1]{S-Chocian}. The proof below uses the two places above
\(29\) on each oriented quotient.

\begin{proof}
Put \(J_i=\operatorname{Jac}(C_i)\).
On each curve let \(P\) and \(R\) be the unique \(K\)-points above
\(t=0\) and \(t=1\), respectively. Above \(t=\infty\), let \(W\) be
the unramified point and let \(v_0,v_1\) be the two points of
ramification index seven, in the order of the paired-disc certificate.
All three are \(K\)-rational.

Let \(\Omega_i\) be the Cayley octad and
\(Q_i=\mathbb F_2^{\Omega_i}/\langle\mathbf 1\rangle\).
The coordinate sum gives an exact sequence
\(0\to J_i[2]\to Q_i\to\mathbb F_2\to0\).
Put \(\mathcal O=\mathcal O_K[1/210]\) and
\(H_i=H^1_{\mathrm{\acute{e}t}}(\mathcal O,J_i[2])\).
Write \(c_i\in H_i\) for the connecting class of \(1\), and put
\(O_i(\xi)=\xi\cup_{e_2}c_i\in H^2_{\mathrm{\acute{e}t}}(\mathcal O,\mu_2)\),
where \(e_2\) is the Weil pairing. Identify \(H_i\) with the classes
unramified outside \(210\). At the good primes outside \(210\) the
Kummer images are unramified, so \(\operatorname{Sel}_2(J_i/K)\subseteq H_i\).
Since \(K\) has class number one, \(\operatorname{Pic}(\mathcal O)=0\).
The Kummer sequence and generic restriction thus identify the supported
target with a subgroup of \(\operatorname{Br}(K)[2]\). On restriction
\(O_i(\xi)\) is the field Brauer class of the same cup product.
The supported descent confines the
possible nonzero invariants to the two places above \(2\) and the
unique place above each of \(5\) and \(7\). Their sum is zero by Brauer
reciprocity, so the image has dimension at most three. Order the four
places as in the paired descent certificate and encode the invariants
\(0,\tfrac12\) by \(0,1\). On the Kummer classes of
\([P-W],[R-W],[v_0-W],[v_1-W]\), in that order, the obstruction matrix is
\[
 \begin{pmatrix}
 1&0&1&0\\
 1&1&0&1\\
 0&1&1&0\\
 0&0&0&1
 \end{pmatrix}.
\]
The other orientation interchanges the first two rows. Columns \(1,2,4\)
are independent, so the corresponding classes span a complement to the
Selmer kernel. The boundary matrix has kernel generated by \((1,1,1,0)\).
With
\(T_i=\operatorname{Sel}_2(J_i/K)\cap\ker O_i\), this gives
\(\dim_{\mathbb F_2}\operatorname{Sel}_2(J_i/K)=3+\dim_{\mathbb F_2}T_i\).

On \(H_i\) the two octad sequences give
\[
  0\longrightarrow\langle c_i\rangle\longrightarrow
  \ker(O_i:H_i\to H^2_{\mathrm{\acute{e}t}}(\mathcal O,\mu_2))
  \longrightarrow\ker(\mathrm{Nm}_i)\longrightarrow0,
\]
where \(\mathrm{Nm}_i\) is the rank-three norm on the fourteen-dimensional
supported octad square-class quotient. See the octad cup-product proof
(T274, \S3), linked from the extracted index in Section~\ref{sec:verification}.
The class \(c_i\) fails the local Kummer condition at \(5\).
Intersecting the obstruction kernel with the Selmer group therefore
gives an injection of \(T_i\) into the eleven-dimensional norm kernel.
The local restrictions used before the dyadic test, including those at
\(5\) and \(7\), confine its image to the plane generated by masks \(164\)
and \(1656\). Mask \(1656\) is the image of the Kummer class of
\([P+R+v_0-3W]\), where the descent certificate labels \(v_0\) as \(U\).
In each orientation the test at the chosen place above \(2\) rules out
mask \(164\) and its sum with \(1656\), leaving the line generated by
\(1656\). This gives \(\dim_{\mathbb F_2}\operatorname{Sel}_2(J_i/K)\le4\).
The Kummer injection then gives \(\operatorname{rk}J_i(K)\le4\).
The pure-field proof index links the completed obstruction and local
calculations for both models.

On both curves use the same two embeddings \(\iota_+,\iota_-\) of
\(K\) into \(\mathbb Q_{29}\), sending \(\sqrt{-7}\) to the roots
congruent to \(14,15\) modulo \(29\), respectively.
At each place above \(29\), the Jacobian of the smooth reduction has
order \(39069\), prime to \(29\). Multiplication by this order puts
each local class in the formal group. Dividing the formal logarithm
by this unit gives an element of \(29\mathbb Z_{29}^3\)
in the integral differential basis. For the logarithm matrix use
the four global divisor classes \([P-W],[R-W],[v_0-W],[v_1-W]\)
in this order. Stack their logarithms at \(\iota_+\) and \(\iota_-\)
and divide by \(29\).
The resulting \(6\times4\) matrix \(M_i\) is integral over
\(\mathbb Z_{29}\). Its first four rows have determinant \(15\)
or \(22\) modulo \(29\), according to the orientation. These classes
therefore span all global logarithms over \(\mathbb Q_{29}\).

Choose an integral lift \(U\) of the Smith row matrix computed
modulo \(29^7\). It has unit determinant. On the exact matrix this gives
\[
        U M_i=\begin{pmatrix} C\\D\end{pmatrix},\qquad
        C\in\operatorname{GL}_4(\mathbb Z_{29}),\qquad
        D\equiv0\pmod{29^7}.
\]
The rows \(\lambda_1,\lambda_2\) of
\(\bigl(-DC^{-1}\ \big|\ I_2\bigr)U\) form a basis for the
exact left kernel of \(M_i\). Since \(C^{-1}\) is integral,
these annihilating forms agree modulo \(29^7\) with the last
two rows of the computed \(U\).

For a global point \(Q\), write \(Q_\pm\) and \(W_\pm\) for the local
images of \(Q\) and \(W\) under \(\iota_\pm\), and \(\log_\pm\) for
the corresponding logarithms. Applying both kernel rows gives
\[
 L_i(Q)=\frac{1}{29}
 \begin{pmatrix}
   \log_+[Q_+-W_+]\\
   \log_-[Q_--W_-]
 \end{pmatrix},\qquad
 \lambda_1 L_i(Q)=0,\qquad \lambda_2 L_i(Q)=0.
\]
The two smooth reductions have \(43\) points each. On each pair
of discs use one free coordinate in \(29\mathbb Z_{29}\) at each place.
Writing \(t=[N:D_t]\), rationality of the parameter gives the
third equation
\[
E=N(Q_+)D_t(Q_-)-D_t(Q_+)N(Q_-)=0.
\]
If both sections vanish at either local point, both terms in \(E\)
vanish by substitution. Such a paired disc passes the raw parameter test
and is retained for the logarithm and lifting tests. If the raw reduction
of \(E\) is zero, the two log equations and \(E/29\) reduce to affine
equations in the two scaled coordinates modulo \(29\). The integral
series determine the equations modulo \(29^7\). In the normalized
logarithms the coefficient of degree \(j\) has valuation at least
\(j-1-v_{29}(j)\), which is at least seven for \(j\ge8\).

In each orientation the raw test excludes \(1591\) pairs and the
affine test excludes \(219\). On each of the remaining \(39\) pairs a
unit minor of two equations gives a unique Hensel lift of the common
residue solution. On \(34\) pairs the third equation is nonzero
modulo \(29^7\) at that lift, excluding the entire pair of discs.
Each of the five other pairs contains a known global point and has a
unit minor for the two logarithm equations alone. Hensel uniqueness
leaves just that point in the pair. The five parameters are
\(0,1,\infty,\infty,\infty\). The rank, precision and uniqueness
certificates are given under \emph{Global rank and the logarithm matrix}
and \emph{Whole paired discs and rational original parameters} in
the extracted proof index described in Section~\ref{sec:verification}.
\end{proof}

The parameter \(\nu\) is finite and distinct from \(0,1\).
Either orientation therefore excludes all six pure fields.

\subsection{The exceptional specialization}

\begin{proposition}\label{prop:septic}
For a signed nonzero pairwise coprime solution to
\eqref{eq:septic-signed}, the algebra \eqref{eq:septic-algebra}
cannot be isomorphic to the field \(F\) of \eqref{eq:septic-roster}.
\end{proposition}

\begin{proof}
The descent in this section follows the fixed-field construction of
Jaswal \cite[\S3]{S-Jaswal}. We derive the local conditions from the
specified field, verify the global linear system, and give a
four-coordinate test for its final obstruction. For the proof,
suppose there is an isomorphism \(A_\nu\simeq F\), and denote by
\(\vartheta\) the image of \(T\). The source orders used below come
from this single fixed field and are checked by the accompanying scripts.

Set $E=F(w)$, $w^2=-35$, and let $\sigma$ fix $F$ and send $w$ to
$-w$. The extension $E/F$ has degree two since $[F:\mathbb Q]=7$.
Write
\[
  \beta=15Z\vartheta,\qquad a_\pm=(35\pm w)/2,\qquad
  V=\beta-Za_+ .
\]
Because $\beta$ generates $F$, its monic characteristic polynomial is
\[
  C_Z(U)=U^5(U^2-35ZU+315Z^2)-15^6 X^5 .
\]
Thus $\beta$ is integral. The $a_\pm$ satisfy
$U^2-35U+315=0$, so $V$ and $\sigma V$ are integral. The identities
\begin{equation}\label{eq:septic-norm}
        V\sigma V=15(15X/\beta)^5,\qquad \sigma V-V=Zw
\end{equation}
also show $V\sigma V\ne0$. Let $S$ be the primes of $E$ above
$3,5,7$. A common prime divisor of $V$ and $\sigma V$ outside $S$
would divide $Z$ and then $\beta$. The polynomial $C_Z$ would force
it to divide $X$, contrary to coprimality. From
\eqref{eq:septic-norm}, the valuation of $V$ outside $S$ is
therefore divisible by five. Put
\[
  M=\{u\in E^\times/E^{\times5}: v_{\mathfrak q}(u)\equiv0\pmod5
                      \text{ for }\mathfrak q\notin S\}.
\]
In additive notation $[V]\in M$ and $(1+\sigma)[V]=[15]$.

Above \(3,5,7\) the respective \((e,f)\) pairs in \(F\) are
\(((1,1),(3,2))\), \(((2,1),(5,1))\) and \(((3,1),(4,1))\).
These pairs give \(3\nmid XZ\), \(5\nmid Z\) and \(7\nmid X\) directly
from the Newton polygon of \(C_Z\). If \(p\in\{3,5\}\) divides \(Z\),
then \(v_p(X)=0\), and the coefficients at degrees \(0,5,6,7\) have
their lower polygon on the single segment from \((0,6)\) to \((7,0)\).
Its slope requires a ramification index divisible by seven. If \(3\mid X\)
and \(m=v_3(X)\), the four coefficient valuations are \(6+5m,2,0,0\).
The first slope is \(-11/6\) for \(m=1\) and \(-(4+5m)/5\)
for \(m\ge2\). The indices at \(3\) permit neither denominator.
Finally, if \(7\mid X\), then \(7\nmid Z\) and the valuations are
\(5m,1,1,0\), with \(m=v_7(X)\ge1\). The first slope is
\(-(5m-1)/5\), which is incompatible with the indices at \(7\).
In the following table the order within each row is that of
\cite[eq.~(3.10)]{S-Jaswal}, determined by the ideal tests in
\texttt{field.py}. Valuations at each prime of $E$ take the value one
on a uniformizer.
\begin{center}
\begin{tabular}{ccll}
\toprule
$p$&$(e,f)$ in $E$&$v_{\mathfrak q}(a_+)$&$v_{\mathfrak q}(V)\bmod5$\\
\midrule
3&$(1,1),(1,1),(3,2),(3,2)$&$2,0,0,6$&$0,1,0,3$\\
5&$(2,1),(10,1),(2,1)$&$1,5,1$&$1,0,1$\\
7&$(4,1),(4,1),(6,1)$&$2,2,3$&$0,0,0$\\
\bottomrule
\end{tabular}
\end{center}
For clarity, the last column holds uniformly for all specializations.
At $3$ the Newton polygon of $C_Z$ has vertices $(0,6),(6,0),(7,0)$.
The unique unit root lies in the degree-one factor, giving
$v_{\mathfrak q}(\beta)=(0,0,3,3)$. Comparing with $Za_+$ gives
$0,0,3$ at the first, third and fourth primes. Equation
\eqref{eq:septic-norm} gives $6$ at the second, whose conjugate is
the first. At $5$ put $m=v_5(X)$. The polygon has vertices
$(0,6+5m),(5,1),(7,0)$. Its root valuations over $\mathbb Q_5$
are $1+m$ and $1/2$, with multiplicities five and two. The two
factors in $F\otimes\mathbb Q_5$ have these degrees and ramification
indices. At the middle prime of $E$ we obtain
$v(\beta)=10(1+m)>5=v(Za_+)$. At either outer prime
$v(\beta)=1$. The sum $v(V)+v(\sigma V)$ is $7+10m$, and
$v(\sigma V-V)=1$. The odd sum gives distinct valuations and
their minimum is one, so both valuations are one modulo five.
At $7$ the constant term of $C_Z$ is a unit. Both factors in the
norm identity are integral and their product is a unit. This proves
the column for all ten primes, following \cite[Prop.~3.6]{S-Jaswal}.

\subsubsection{The 125 global classes}
Write $\mathcal O_{E,S}$ for the ring of $S$-integers. Taking the
fifth root of the fractional ideal outside $S$ gives an exact sequence
\[
  1\longrightarrow \mathcal O_{E,S}^{\times}/\mathcal O_{E,S}^{\times5}
  \longrightarrow M\longrightarrow\operatorname{Cl}(\mathcal O_{E,S})[5]
  \longrightarrow1.
\]
The program \texttt{class-quotient.gp} constructs $E$ from $h$ and
$w^2+35$, obtains the candidate group $\mathbb Z/2\mathbb Z$ and checks
\texttt{bnfcertify(K,1)=1}. In this mode PARI certifies unconditionally
that the ordinary class group is a quotient of the displayed group
\cite{S-PARI}. Its localization is a further quotient, so the last
term of the sequence vanishes. The signature of $E$ is $(0,7)$ and
$|S|=10$. The $S$-unit rank is thus $6+10=16$. Since
$4\nmid14=[E:\mathbb Q]$, the field contains no primitive fifth root of
unity. It follows that $\dim_{\mathbb F_5} M=16$.

Let $g_j=(A_j(v)+wB_j(v))/506030$ for $1\leq j\leq16$, with integer
coefficients from \cite[Table~5]{S-Jaswal} and its data archive
\cite{S-JaswalData}, transcribed in
\path{septic/verify.py}. Multiplication in the degree-fourteen field gives
monic integral characteristic polynomials, with constant terms
$9$ four times, $15$ three times, $21$ three times, and $1$ six
times. A separate integer determinant calculation evaluates each
characteristic polynomial at $0,1,\ldots,14$, which determines it
uniquely. Hence all sixteen elements are $S$-units, including at primes
dividing the displayed denominator outside $S$.

Choose degree-one places at the primes $11$, $151$, $281$, $401$,
$431$, $491$ and $571$ by specifying simple roots $v_p,w_p$ of $h$
and $W^2+35$ modulo $p$. Hensel lifting defines embeddings
$E\hookrightarrow\mathbb Q_p$. For a $p$-adic unit $u$, define a row
entry $j$ by $\bar u^{(p-1)/5}=\zeta^j$ with a chosen primitive fifth
root $\zeta\in\mathbb F_p$. The sixteen rows selected by
\texttt{independence.py}, applied to the $g_j$, have integer determinant
$-6022748288\equiv2\pmod5$. Every fifth-power relation is killed by
these rows, proving that the $[g_j]$ form a basis for $M$.

Write $J$, $J_\sigma$ for the resulting character matrices on $g_j$,
$\sigma g_j$ and $b$ for the column of characters of $15$. Let $D$
consist of the $S$-valuations of the generators and $d$ the last column
of the table, stacked in order. The exponent vector $c$ of $[V]$
satisfies
\[
                       (J+J_\sigma)c=b,\qquad Dc=d
                       \quad\text{over }\mathbb F_5.
\]
The file \texttt{global-rows.json} records these $26$ rows and a
$13\times13$ minor with integer determinant $132102\equiv2\pmod5$.
Writing $e_i$
for the $i$th standard basis vector, the solutions are
\begin{align*}
 c &= c_0+\alpha e_{11}+\gamma(e_{12}-e_{13})
                         +\rho(e_{14}-e_{15}),\\
 c_0&=(1,1,0,3,1,0,1,0,0,0,0,0,4,0,0,1),\qquad
 \alpha,\gamma,\rho\in\mathbb F_5 .
\end{align*}
Substitution verifies the constant solution and three independent
kernel vectors. The displayed minor proves that these give all solutions.

\subsubsection{Two residue characteristics}
At $p=11,19$ the polynomial $h$ has squarefree reduction, with factor
degrees $(1,2,4)$ and $(1,2,2,2)$, respectively. Thus the reduction
of the full ring of integers of $F$ is the product of those finite
fields. If $b_i$ is the image of $\beta$ in the factor of degree
$d_i$, multiplication by $\beta$ on an integral basis yields
\[
      \overline{C_Z}(U)=\prod_i\prod_{j=0}^{d_i-1}(U-b_i^{p^j}).
\]
This preserves multiplicities even when $p$ divides the index of
$\mathbb Z[\beta]$. When $p\mid Z$, primitivity gives $p\nmid X$.
All units of $\mathbb F_p$ are seventh powers, so a rescaling of $U$
gives $U^7-15^6$ with factor degrees $(1,3,3)$ at $11$ and $(1,6)$
at $19$. These are impossible in the two products. For $p\nmid Z$,
normalize by $Z$, so $t=\nu\bmod p$ is defined. The surviving $t$ are
$3,7,8$ at $11$ and $0,14,17$ at $19$. In particular the repeated
root at $t=1$ gives no admissible tuple. At $t=0$ the two distinct
simple scalar roots at $11$ require two degree-one factors. At $19$
the surviving quadratic at $t=0$ occupies exactly one of the three
quadratic components, and the five other roots are zero. The program
\path{septic/verify.py} factors for every $t$, distributes all Frobenius
orbits with their multiplicities, and checks that $tZ^7$ and
$(1-t)Z^7$ are fifth and third powers modulo $p$.

For a prime $\mathfrak q$ above either $p$, let $k_{\mathfrak q}$
denote its residue field. Its angular character $\lambda_{\mathfrak q}$
is the discrete logarithm, to a primitive fifth root, of the
$(|k_{\mathfrak q}|-1)/5$ power of the unit part of the argument,
using $p$ as uniformizer. We use the ordering and roots of unity of
\cite[Table~2]{S-Jaswal} in both evaluations, on $\beta-Za_+$ and
on the $g_j$. At a place above $19$ where $V$ reduces to zero,
$\sigma V$ reduces to $Zw$. Its square belongs to $\mathbb F_{19}^\times$.
Consequently $(Zw)^{36}=1$, while the character takes the $72$nd power
in $\mathbb F_{19^2}^\times$. The scalar $15$ has trivial character
as well. Applying the angular character to \eqref{eq:septic-norm}
gives $\lambda_{\mathfrak q}(V)=0$ for every possible valuation.

Here are all patterns after the power checks and the angular completion.
Each digit represents an element of $\mathbb F_5$.
\[
\begin{array}{c|l}
 11 & 020220,\ 114302,\ 203434\\
 19 & 0024222,\ 1212311,\ 1231033,\ 2433043,\ 2441034,\\
    & 3104220,\ 3120202,\ 4313341,\ 4342314 .
\end{array}
\]
Call the two resulting character vectors $u$ and $v'$, and number
entries from one. The local rows give $u_4-u_1=2$ and
$v'_3-v'_5\in\{0,1,3,4\}$. Evaluating the same four characters on
the affine basis gives
\[
                 u_4-u_1=3-\alpha,\qquad v'_3-v'_5=2\alpha .
\]
The first equality forces $\alpha=1$ and the second would give the
missing value $2$. Equivalently, of the $125$ global classes, $15$
pass at $11$, nine pass at $19$, and none pass at both.
\end{proof}

The field list \eqref{eq:septic-roster} is exhaustive under the
irreducibility and local restrictions above. The pure-field
argument excludes the first six entries and
Proposition~\ref{prop:septic} excludes the last.
This proves Proposition~\ref{prop:septic-all}.

The supplementary directory \path{septic} includes
the coefficient data, the residue-field arithmetic and a driver
\texttt{check.py}. The programs in this directory replay the
exceptional-field descent and its finite obstruction using SageMath,
PARI/GP and Python.
In \texttt{formal/BakerBeal.lean}, the theorem
\texttt{fixed\_field\_local\_patterns} transports the specialization to
the two residue characteristics. The theorem
\texttt{fixed\_field\_affine\_exclusion} derives a contradiction from
the local symbols of a common affine class.

\section{The exponents 3, 4 and 11}\label{sec:fourth}

\begin{proposition}\label{prop:fourth}
Let \(u,v,c\) be nonzero pairwise coprime integers satisfying
\(u^4+v^3=c^{11}\). Put \(H=\max(u^4,|v|^3,|c|^{11})\) and
\(R=\rad(|uvc|)\). Then \(H\) and \(R\) cannot satisfy \eqref{eq:baker}.
Consequently, a positive primitive solution of the Beal equation
satisfying \eqref{eq:baker} cannot have original exponents \(3,4,11\)
in any order.
\end{proposition}

For the last assertion, write the positive equality with all terms on
one side. Choose its overall sign so that the fourth power is positive,
then absorb the remaining signs into the odd roots. This preserves
\(H\), \(R\) and coprimality in every placement.

For a signed solution satisfying \eqref{eq:baker},
Appendix~\ref{app:fourth-check} rules out unit bases. Write
\(F\colon y^2=x^3+3vx-2u^2\) and
\[
 j_0=j(F)=1728v^3/c^{11},\qquad 1728-j_0=1728u^4/c^{11}.
\]
The modular assignment of Section~\ref{sec:reduction} for \((u^2,v,c)\)
gives \(F^{(d)}[11]\simeq E[11]\) for a listed pair \((E,d)\).
The congruences and two height searches in Appendix~\ref{app:fourth-check}
leave \(E=864\mathrm b1\) and \(d\in\{2,-6\}\). We now eliminate both
assignments. \cite[\S\S2, 7.1--7.2]{R-FNS}

The two assignments have the same line field. The arithmetic below
checks the input for \(864\mathrm b1\) in the \(5\)-isogeny descent of
Jaswal \cite[Propositions~3.7, 6.2 and~6.4 and Table~9]{F-Jaswal}.
We certify the class-group quotient and Kummer images over this field,
then verify the fibre conditions with \(u^4\) in the Frey formula.
The other conductor-\(864\) assignments are handled separately in
Appendix~\ref{app:fourth-check} using Baker bounds and signed searches.

\subsection{The field of an \(11\)-torsion line}

Let \(J=X_0(11)\colon y^2+y=g(x)=x^3-x^2-10x-20\), with origin the
cusp at infinity. Away from the branch values \(0,1728,\infty\), its
degree-\(12\) map to the \(j\)-line parametrizes the twelve lines of the
\(11\)-torsion. A quadratic twist acts on the representation by
scalars, which preserve the lines. Since \(j_0\) avoids the three
branch values, its fibre has the same Galois set of geometric points as
the fibre at \(j(E)=-13824\). The latter is a single orbit, as the
specialized degree-\(12\) polynomial is irreducible modulo \(17\).
Thus the entire fibre at \(j_0\) is \(\operatorname{Spec}K\), where \(K\)
is the field of a line of \(E[11]\). It gives a \(K\)-point \(Q\) of
\(J\) whose conjugates are all the fibre points.
\cite[\S7.2, equations~(7.2)--(7.4)]{R-FNS}

Write the published \(j\)-map as
\[
        j(x,y)=\frac{a(x)+b(x)y}{(x-16)^{11}}.
\]
Eliminating \(y\) gives the monic \(x\)-coordinate polynomial \(G(x,j)\).
Choose a root \(\alpha\) of \(G(X,-13824)\) and identify the line field
with \(K=\mathbb Q(\alpha)\). We use the point
\[
        P=\left(\alpha,\frac{-13824(\alpha-16)^{11}-a(\alpha)}
                              {b(\alpha)}\right)
\]
above \(j=-13824\). Its coordinates satisfy the curve equation by the
elimination identity. The denominators of these formulas are nonzero
at \(\alpha\), since it has degree twelve and \(\deg b=10\).
The field \(K\) has signature \((2,5)\) and two completions at \(5\),
both unramified of degree six. We order the places \(w_1,w_2\) by the
minimal polynomials of the reductions of \(\alpha\) in
Section~\ref{subsec:fourth-surviving}. The script \texttt{b\_check.py}
checks the specialization, irreducibility test, and the reductions
of \(P\). There are two places above \(11\), forming a set \(S\).
The script \texttt{b\_class.gp} verifies that the ordinary class group
of \(K\) is a quotient of \(\mathbb Z/2\mathbb Z\). This gives
\(\operatorname{Cl}(\mathcal O_{K,S})[5]=0\).

\subsection{The global and local Kummer images}

Put \(T=(5,5)\), of order five, and write
\(\psi\colon J\to J'=J/\langle T\rangle\) for the quotient and
\(\widehat\psi\colon J'\to J\) for its dual. Both curves have good
reduction outside \(11\). At each good finite place the kernel of
\(\psi\) extends to the constant \'{e}tale group, also at \(5\) since
\(T\) has nonidentity reduction. The local Kummer image for \(\psi\)
therefore consists of unramified characters. At a place \(w\mid 11\)
the two split multiplicative fibre types are \(I_{5e_w}\) and \(I_{e_w}\).
The pullback scales on invariant differentials are units because their
product is \(5\). The local isogeny index formula then gives
\(\#(J'(K_w)/\psi J(K_w))=5e_w/(5e_w)=1\).
An everywhere unramified character of order five factors through the
ordinary class group. In particular it is trivial at real places,
whose decomposition group has order at most two. The class-group
bound gives \(J'(K)=\psi J(K)\).
\cite[Props.~2.5 and 2.7]{F-Cesnavicius}\cite[Lemma~3.8]{F-Schaefer}

The dual finite flat kernel is \(\mu_5\) at good finite places. Its
local Kummer image consists of unit classes, also above \(5\), by the
flat Kummer sequence over the local integer ring. Since
\(\widehat\psi\psi=[5]\), the resulting map embeds \(J(K)/5J(K)\) into
\[
 K(S,5)=\{[a]\in K^\times/K^{\times5}:5\mid v_w(a)\text{ for }w\notin S\}.
\]
The Weil pairing with \(T\) identifies \(J[5]/\langle T\rangle\)
with the dual kernel \(\mu_5\). The corresponding component of the
Kummer map \(\delta\) is given by the evaluation of
\[
    f_T=(x-4)y-4x^2+30x-55
\]
off \(O,T\). Indeed, \(f_T\) has norm \(-(x-5)^5\) under \(y\mapsto-1-y\),
its value at \(-T\) is \(-11\), and its pole at \(O\) has order five
with fifth-power leading coefficient. Thus it has divisor \(5(T)-5(O)\).
Evaluation at \(-T\) gives \(\delta(T)=[1/11]\). With \(t=-x/y\) at \(O\),
the expansion of the normalized function begins
\(-t^5f_T=1+4t+O(t^2)\). The isogeny, local reduction and function
identities are checked in \texttt{b\_isogeny.gp}.
\cite[Prop.~2.3]{F-CremonaEtAl}

The \(S\)-unit theorem and \(\operatorname{Cl}(\mathcal O_{K,S})[5]=0\)
give \(\dim_{\mathbb F_5}K(S,5)=8\). There is no nontrivial fifth root
of unity in \(K\), which has a real embedding. At either \(w\mid 5\),
write \(q_w=5^6\). A unit \(a\) has additive coordinate
\((a^{q_w-1}-1)/5\bmod 5\) in the residue field. This identifies the
unit quotient by fifth powers with the additive residue field. Indeed
the prime-to-five roots of unity have trivial quotient, and raising
\(1+5z\) to the fifth power maps \(1+5\mathcal O_w\) bijectively
onto \(1+25\mathcal O_w\) by Hensel's lemma.
The eight supplied \(S\)-unit representatives come from Jaswal's
degree-\(12\) descent \cite{F-Jaswal,F-JaswalData}. The scripts check
that each representative and its inverse are integral outside \(S\).
The eight units have independent combined coordinates,
so the restriction of \(K(S,5)\) is injective with image \(\Sigma\)
of dimension eight. Put
\(\Theta=\bigoplus_{w\mid 5}\mathbb F_5\delta_w(T)\).
Both components of \(\delta(T)\) are nonzero and the combined span
\(\Sigma+\Theta\) has dimension nine. Therefore
\(\Sigma\cap\Theta=\mathbb F_5\delta(T)\).

\subsection{The fibre computation at 5}

The trace of \(E\) at \(5\) is \(2\). If \(5\mid c\), the primitive
Frey model is multiplicative at \(5\) and its twisted semisimple trace
is \(\pm6\bmod 11\). Thus \(5\nmid c\). Good reduction and the trace
condition give \(j_0\bmod 5\in\{1,3\}\). The enumeration of the
short Weierstrass models over \(\mathbb F_5\) in
\path{fourth/b_characteristic5.py} checks both twists. For the twist \(d=2\),
the only good pair is \((u,v)\equiv(0,3)\bmod5\), with \(j_0\equiv3\bmod5\).

For \(j_0\equiv1\pmod 5\) and each \(j_0\bmod25\), the fibre polynomial
has two simple irreducible sextic factors modulo \(5\). Lift each possible
root modulo \(25\). At every lift the \(j\)-map determines the
\(y\)-coordinate with unit denominator, and \(f_T\) is a unit.
The full-fibre condition forces the two sextic factors to be assigned
bijectively to the two places. This gives \(2\cdot6^2=72\)
tuples of local roots for each of the five residues
\(1,6,11,16,21\bmod25\).

For \(j_0\equiv3\pmod5\), the fourth power in \(1728-j_0\) gives
\(j_0=1728-25ws^2\) with \(w\in\{1,2\}\) and \(0\ne s\in5\mathbb Z_5\).
These choices represent the two unit square classes. At the centre
\(G(x,1728)=H_6(x)^2\). The reduction of \(G(x,j_0)\) modulo \(5\)
is the same square for both choices. The two simple cubic factors of
\(H_6\bmod5\) each split into three roots over either degree-six residue
field, giving six distinct centres in each field. Let \(x_0\)
be a lift of such a root with \(H_6(x_0)=0\), and put \(x=x_0+5sz\).
The polynomial \(G(x,j_0)/(25s^2)\) in \(z\) reduces to
\[
 H_6'(x_0)^2 z^2-wG_j(x_0,1728).
\]
Its two roots are simple. For \(w=1\) the right-hand ratio
\(wG_j/H_6'^2\) is nonsquare over the cubic residue field, and for
\(w=2\) it is square, as checked at all centres. Hensel lifting gives
twelve distinct roots of \(G\) in the maximal unramified extension of
\(\mathbb Q_5\). Write \(\mathrm{Frob}_5\) for arithmetic Frobenius
on these roots. Its cube interchanges the two roots above each centre
in the first case and fixes both in the second. Since each orbit of
centres has length three, the orbit types of \(\mathrm{Frob}_5\) on
the twelve roots are \((6,6)\) and \((3,3,3,3)\), respectively. Only
the first matches the two degree-six completions of \(K\). All lifts
reduce to their centre coordinates
modulo \(25\). The ordered assignments to distinct cubic orbits give
\(2\cdot3^2=18\) pairs of centres, each accounting for four pairs of
branches.

The script \path{fourth/b_check.py} computes the two unit characters for the \(378\) representative
pairs covering all \(432\) assignments and tests membership in \(\Sigma\).
Exactly one pair survives. It is the
one for the known point \(P\) above \(j=-13824\), on an \'etale
branch of the \(j\)-map
with \(j_0\equiv1\bmod25\). Thus the required twist is \(d=-6\),
since \(d=2\) forces \(j_0\equiv3\pmod5\).
The same script checks that at each place exactly one local root
modulo \(5\) gives the surviving character. Consequently a \(Q\) with
that tuple is on the same local branches as \(P\).

\subsection{Uniqueness on the surviving branch}\label{subsec:fourth-surviving}

Suppose \(j(Q)-j(P)=5^n b\ne0\) with \(n\ge2\) and
\(b\in\mathbb Z_5^\times\). At each place, ordinary implicit
differentiation gives
\[
 \frac{t(Q-P)}{5^n}\equiv b\gamma_w\pmod5,\qquad
 \gamma_w=\left.-\frac{G_j}{G_x(2y+1)}\right|_{P,w}.
\]
This is an identity of first-order differences modulo \(5^{n+1}\).
The differences lie in the square-zero ideal \(5^n\mathcal O_w/5^{n+1}\)
and \(dx/(2y+1)\) identifies their translations to the identity.
The normalizing parameter \(t\) has this differential there.
At \(w_1,w_2\), respectively, the reduction of \(x(P)=\alpha\) has
minimal polynomial the corresponding factor of \(G(X,-13824)\)
over \(\mathbb F_5\),
\[
\begin{aligned}
 f_1(X)&=X^6+X^5+X^4+2X^3+2X^2+X+4,\\
 f_2(X)&=X^6+4X^5+4X^4+2X^3+2X^2+X+2.
\end{aligned}
\]
In each residue field use the power basis \(1,X,\ldots,X^5\),
where \(X\) is the residue of \(x(P)\). In these coordinates the form
\[
        (0,1,0,0,1,2\mid 0,3,2,1,1,0)
\]
annihilates \(\Sigma+\Theta\) and takes value \(2\) at
\(\gamma=(\gamma_w)_w\).
Thus \(\gamma\) lies outside \(\Sigma+\Theta\).

To divide \(Q-P\) locally, complete the good integral model of \(J\)
at its identity. The coordinate \(t\) is a parameter there and the
completed addition law has integral coefficients. Its inverse is
\(-t+O(t^4)\), by \(y\mapsto-1-y\) and the pole
order of \(y\). This gives zero quadratic coefficient in the group law
and hence \([5](t)=5t+O(t^3)\) with integral coefficients. On
\(5^m\mathcal O_w\) for \(m\ge1\), this map is bijective onto
\(5^{m+1}\mathcal O_w\), preserving the leading digit under division.
In fact \([5](5^m z)/5^{m+1}=z+5^{2m-1}h(z)\) for an integral
convergent power series \(h\) on \(\mathcal O_w\), and the equation for
\(z\) lifts uniquely from each residue by Hensel's lemma.
After \(n-1\) divisions let \(Y=(Y_w)_w\) be the local tuple at first
depth. At that depth the coordinate of \(f_T\) is \(t/5\bmod5\), since
\(4(q_w-1)\equiv1\pmod5\). Thus \(\delta(Y)=b\gamma\).

We explain why this tuple must have character in \(\Sigma+\Theta\).
Let \(D\) be the restriction of a global point and suppose \(D=5Z\)
with \(Z\) in the local formal group. Then the local character of
\(D\) is zero. Injectivity on \(K(S,5)\) supplies a global fifth root
of the point. Its restriction differs from \(Z\) by local fifth
torsion. Each local fifth-torsion group is generated by \(T\). If it
were larger, the Weil pairing would give fifth roots of unity in the
unramified local field. If \(Z\) has depth at least two, its local
character is zero by one further formal division. The character of
the torsion difference is now in \(\Sigma\cap\Theta\).
Each component is injective on its order-five subgroup, and the
intersection is generated by the global character of \(T\). Thus one
global multiple of \(T\) removes all the corrections. Iterate until
the last division. Its local correction has character in \(\Theta\)
and the restricted global root has character in \(\Sigma\), proving
the desired containment. The induction and torsion correction are
checked as \texttt{BakerBeal.Isogeny.first\_depth\_character} and
\texttt{BakerBeal.Isogeny.lift\_local\_torsion}.

This contradicts \(\delta(Y)=b\gamma\). Therefore \(j(Q)=-13824\).
It follows that \(v^3=-8c^{11}\) and \(u^4=9c^{11}\).
Coprimality forces \(c=1\), which would give \(u^4=9\).
This eliminates both remaining twists and proves the proposition.

\section{The fifth, eleventh and cubic powers}\label{sec:eleventh}

\begin{proposition}\label{prop:eleventh}
Let $a,b,c$ be positive, pairwise coprime integers. If one of
$a^5,b^{11},c^3$ is the sum of the other two, its height
$H=\max(a^5,b^{11},c^3)$ fails \eqref{eq:baker}, with $R=\rad(abc)$.
\end{proposition}

The unit-base argument of Section~\ref{sec:reduction} applies in
every placement. Pairwise coprimality permits at most one even base,
and with three odd powered terms no term can be the sum of the other
two. Thus the enumeration below starts with \(a,b,c>1\) and \(2\mid R\).

There are two indices that make the computation finite. The first is the
number $k=\omega(R)$ of distinct primes. The second is $D=abc/R$, which
records their multiplicities. Write $P_k$ for the product of the first $k$
primes, $s=103/165=1/5+1/11+1/3$, and $g_k=6/(5k!)$.

\subsection{Heights and prime multiplicities}
Let the two summands be $tH$ and $(1-t)H$, with exponents $i$ and $j$,
respectively. Maximizing at $t=j/(i+j)$ gives
\[
 DR\le M_{ij}H^s,\qquad
 M_{ij}=\left(\frac j{i+j}\right)^{1/i}
         \left(\frac i{i+j}\right)^{1/j}.
\]
In particular $DR\le 2^{-2/11}H^s$, since the two normalized summands
contribute at most $[t(1-t)]^{1/11}$. Strict inequality \eqref{eq:baker}
then requires
\begin{equation}\label{eq:eleven-score}
 1<\frac{g_k^{103} M_{ij}^{165}(\log R)^{103k}}
              {D^{165} R^{62}} .
\end{equation}
The number $M_{ij}^{165}$ is rational in all three placements. The
logarithmic derivative of the right side with respect to $\log R$ is
$103k/\log R-62$. At $25\le k\le33$ it is already negative at $P_k$.
Thus substituting $P_k$ in \eqref{eq:eleven-score} bounds $D$, and
substituting any larger radical gives an upper endpoint test. For a
height cutoff one takes $y=s\log H+\log(M_{ij}/D)$. A necessary
inequality is $\log g_k+y-\log H+k\log y>0$ whenever a radical is possible.
The derivative $s-1+ks/y$ decreases with $H$.

For completeness the upper bound on $k$ needs an infinite-tail argument.
Put $\lambda=62/103$. Even with $M_{ij}=D=1$ the quantity
$g_k R^{-\lambda}(\log R)^k$ must exceed one. For $k\ge34$ its
logarithmic derivative is at most $-\lambda+k/\log P_k<-1/3$,
since the mean $\log P_k/k$ increases. If $p$ is the next prime, the
ratio of successive primorial values is at most
$p^{-\lambda+k/\log P_k}\log p$. This uses
$(1+\log p/\log P_k)^k\le p^{k/\log P_k}$ and
$\log P_{k+1}/(k+1)\le\log p$. For $p\ge149$ the upper bound
$(\log p)/p^{1/3}$ decreases and is below one. The initial score at
$P_{34}$ is also below one. This proves $k\le33$.

The lower-height comparison uses $R\le 2^{-2/11}H^s$. At $H=2^{176}$
the endpoint score is negative for $k\le21$, and at $H=2^{184}$ for
$k\le22$. In both ranges the term with the largest indicated $k$
dominates at the upper radical and the logarithmic derivative in $H$ is
negative thereafter. For $k=23,24$ the placement-specific factors
$M_{ij}$ give the strict upper bounds $2^{192},2^{201}$ on $H$,
respectively. All logarithms in the endpoint tests
are enclosed between rationals. The same test with $k\le33$ and $H=2^{290}$ gives a uniform upper height $H<2^{290}$ for the elementary reference enumeration. For example, after range reduction to
$1\le x\le2$, take $v=(x-1)/(x+1)$ and sum
$2\sum_{j=0}^{m-1}v^{2j+1}/(2j+1)$. The error is at most
$2v^{2m+1}/((2m+1)(1-v^2))$. The input data and scripts for these
strict comparisons are identified in the supplement.

\subsection{What has to be enumerated}
The first four height intervals end at $2^{120},2^{152},2^{159}$ and
$2^{176}$ and include their right endpoints. Complete power-sum searches
on the literal signature have empty primitive lists there. In the last of these intervals the unrestricted, all-gcd enumeration
tests $a^5+b^{11}$, $a^5-b^{11}$ and $b^{11}-a^5$ for a positive cubic
power, thereby covering all three totals. The next interval,
$(2^{176},2^{184}]$ in height, has separate searches for
$\gcd(b,30)=1$ and $\gcd(b,30)>1$. The first search starts from the
$28\,931$ coprime-to-$30$ labels in $2\le b\le108\,495$. The signed
modulo-$31$ test leaves $27\,065$ labels, for which it tests all
three totals. For $\gcd(b,30)>1$, put $U=2^{184}$
and $L=\lfloor U^{1/15}\rfloor=4927$. Here $k\ge22$, so
$ac$ has at least $22-\omega(b)$ distinct prime divisors outside $b$.
Bounding the least possible product of this many primes, as in the
divisor argument below, forces enough factors from $[7,113]$ even when
$ac$ has repeated primes. The two programs share lists of 74,325 bases
and 1,492 squarefree divisors. A separate domain check applies the three
placement inequalities and minimizes over the number of primes in
$[7,113]$. Each program makes 221,785,800 ordered tests and returns an
empty primitive list.
On $(2^{184},2^{201}]$ a search over all $b$ excludes $k\ge21$,
whereas \eqref{eq:baker} requires $k\ge23$. Here $L=10809$.
After the signed modulo-$31$ test the roster has $296261$ labels with
$b^{11}\le2^{201}$, of which $296260$ have $b>1$. The search keeps
the unit label and divides the roster into 30 groups.
For a group's cutoff $S\le761$, the product test uses at least
$21-\omega(b)$ distinct primes outside $b$. It forces enough primes
in $[7,S]$ that their product exceeds $L^2$. The compulsory-divisor
argument below then applies with that interval and with repeated
prime factors allowed. The two programs check $2\,852\,937\,340$
ordered tests. The supplement supplies the cutoffs, domain
constructions and signed power searches for these computations.

Above $2^{201}$, the multiplicity tests in \eqref{eq:eleven-score} give
\[
\begin{array}{c|ccc}
 k&25,26&27,28,29&30,31,32,33\\ \hline
 D\ \text{at most}&3&2&1 .
\end{array}
\]
For $D\le3$, any repeated prime occurs in just one base. Thus $b$ is a
unitary divisor of $DR$, meaning $\gcd(b,DR/b)=1$. The search proceeds
either by fixing $b$ and forcing a divisor of $a$ or $c$, or by
enumerating $R$ and then allocating its prime powers to the bases.
In the latter method, a lower bound for a partial prime product comes
from filling every vacant place with the least eligible prime. An
independent count replaces primes of $P_k$ by larger primes and compares
the number of allowed supports. For each radical, two implementations
visit the eligible unitary divisors $b$. They filter by modular
conditions for the possible totals and perform exact tests on the
remaining candidates.

For an independent reconstruction, let \(M=DR/b\) and \(B=b^{11}\).
The candidates for \(a\) are the positive integer roots of
\[
 a^8-Ba^3+M^3,\qquad a^8-Ba^3-M^3,\qquad a^8+Ba^3-M^3 .
\]
The first polynomial decreases and then increases, with the change
at \(8a^5=3B\). The second has the sign of the increasing function
\(a^5-(M/a)^3-B\). The third increases on positive arguments.
Integer bisection thus exhausts the roots, using two intervals in
the first case. Retain a root only if \(a\mid M\),
\(\gcd(a,M/a)=1\) and the original height and power tests pass.
The supplementary reference program implements this procedure for
every high row. The full verification replay uses the native searches
for the exclusions, and the complete elementary comparison reported
here is for \((D,k)=(1,33)\). The native prime-product search compares two methods,
one using a unit-normalized equation modulo auxiliary primes
and the other using the signed power equation with fixed \(ac\).
It compares the resulting exact equality lists. The compulsory-divisor
search below avoids enumerating the full list of supports in the other
rows.

Tables~\ref{tab:eleven-coverage} and~\ref{tab:eleven-final} cover the
sixteen pairs $(D,k)$ above $2^{201}$. They split some pairs by
$\gcd(b,30)$. At $k=33$ only the cubic total and five radicals satisfy
the upper comparison. The native search tests all three placements
on these radicals with the inclusive cap $b\le59\,162\,587$ from
$H<2^{284}$. Its $1\,038\,492$ visits include one unit per radical,
giving $1\,038\,487$ nonunit visits. The elementary reference combines
$b\le2^{27}$ with the height limit $2^{290}$, giving the effective cap
$b\le86\,346\,619$ and $1\,233\,929$ nonunit visits on the same radicals.
Both caps cover the required cubic-total case.
The supplementary index identifies the bounds, input counts and
commands for each search.

\begin{table}[htbp]\centering\small
\caption{Searches for $H>2^{201}$ outside the eight domains of
Table~\ref{tab:eleven-final}.}\label{tab:eleven-coverage}
\begin{tabular}{@{}ccll@{}}\toprule
$D$ & $k$ & Further restriction & Enumeration \\ \midrule
$1$ & $25$--$30$ & $\gcd(b,30)=1$ & compulsory divisors, primes $\le89$\\
$2$ & $25$--$29$ & $\gcd(b,30)=1$ & compulsory divisors, primes $\le89$\\
$3$ & $25,26$ & all $b$ & $R\le4P_{25},2P_{26}$, respectively\\
$1$ & $31$ & all $b$ & $10R\le81P_{31}$ and $b<2^{24}$\\
$1$ & $32,33$ & all $b$ & full prime-product lists\\
$2$ & $27$--$29$ & $\gcd(b,30)>1$ & three bounded radical lists\\
\bottomrule\end{tabular}
\end{table}

\subsection{A compulsory divisor}
This method applies to $D=1$, $25\le k\le30$, and $D=2$,
$25\le k\le29$, for the coprime-to-$30$ eleventh bases. It also
applies to the eight searches for $\gcd(b,30)>1$ in
Table~\ref{tab:eleven-final}. Each row uses an inclusive upper height
$U=2^h$ covering the three placement-specific bounds.
Let $L=\lfloor U^{1/15}\rfloor$. For $D=1$ the number $b$ is squarefree.
For $D=2$ its odd part is squarefree and $v_2(b)\in\{0,2\}$,
since one base contains the entire factor $4$. Put $w=2$ if $D=2$ and
$b$ is odd, and $w=1$ otherwise. Then $ac=w\rad(ac)$.
Write $R_{\max}$ for the inclusive integer upper bound for $R$ in
the row, taking the maximum over its possible placements. In
particular, the verified strict bound $1000R<uP_k$ in a squarefree
placement contributes $\lfloor(uP_k-1)/1000\rfloor$ to this maximum.
No prime in $R$ exceeds $R_{\max}/P_{k-1}$. Exhaustive reduction of
the three sum equations modulo $31$ also rules out $b\equiv\pm10$.
Testing $H=(b_{\max}+1)^{11}$ in each placement gives the bounds
$b\le b_{\max}$ in \path{eleventh/high-coprime.md}.
For example, $b_{\max}=555185$ at $(D,k)=(1,25)$.
These tests and $b^{11}\le U$ give the initial list of possible $b$.

Set $W=U-b^{11}$. For given $b$, upper bounds on $ac$ in the three
placements are
\[
\begin{split}
 &\lfloor U^{1/5}\rfloor\lfloor W^{1/3}\rfloor,\qquad
  \lfloor U^{1/3}\rfloor\lfloor W^{1/5}\rfloor,\\
 &\left\lfloor(3^3 5^5(b^{11})^8/8^8)^{1/15}\right\rfloor.
\end{split}
\]
The last formula follows from $a^5:c^3=3:5$ at the real maximum.
Take the largest of the three bounds and reduce it further by
$DR_{\max}/b$ and $2^{-2/11}U^s/b$. Call the resulting bound $T$.

The integer $ac$ contains $n=k-\omega(b)$ distinct primes outside $b$.
If $w$ times the product of the first $n$ such primes exceeds $T$,
discard $b$. For each remaining $b$, let $j$ be the least number of
primes $p\ge7$ outside $b$ whose initial product exceeds $L^2$
(the primes are taken in increasing order). Compute the least product
of $n$ primes outside $b$ using at most $j-1$ primes from $[7,S]$,
where $S=89$ when $\gcd(b,30)=1$ and $S=109$ in
Table~\ref{tab:eleven-final}.
For each fixed count $i\le j-1$ take the $i$ smallest primes inside
and the $n-i$ smallest outside the interval, excluding divisors of $b$
on both sides. Take the minimum over feasible $i$.
The two domain programs verify in every retained row that this minimum
times $w$ exceeds $T$. Thus $ac$ has at least $j$ eligible prime
divisors in $[7,S]$. Their product exceeds $L^2$, so the portion
dividing $a$ or the portion dividing $c$ exceeds $L$. Remove prime
factors until a divisor $d>L$ is minimal for divisibility.
It is squarefree, and $d/\min_{p\mid d}p\le L$ characterizes minimality.
This is the complete divisor list used in the search.

\begin{table}[htbp]\centering\small
\caption{Eight domains with $\gcd(b,30)>1$. Each $(b,d)$ is checked with $d$ dividing
the fifth base and with $d$ dividing the cubic base.}\label{tab:eleven-final}
\begin{tabular}{@{}rrrrrr@{}}\toprule
$D$ & $k$ & $h$ & values of $b$ & divisors $d$ & ordered tests\\\midrule
2&25&204&38,169&2,521&192,448,098\\
2&26&213&39,537&2,541&200,927,034\\
1&25&210&144,631&2,529&731,543,598\\
1&26&219&208,324&2,593&1,080,368,264\\
1&27&228&308,454&2,764&1,705,133,712\\
1&28&237&359,919&3,144&2,263,170,672\\
1&29&246&372,941&3,825&2,852,998,650\\
1&30&255&395,874&4,946&3,915,985,608\\
\bottomrule\end{tabular}
\end{table}

\subsection{Recovering the opposite base}
When $d\mid a$ the equation forces $c^3\equiv\pm b^{11}\pmod{d^5}$.
When $d\mid c$ it forces $a^5\equiv\pm b^{11}\pmod{d^3}$. In
both cases write $u$ for the opposite base, $e$ for its exponent and
$M=d^{15/e}$. The strict inequality $d^{15}>U$ gives $0<u<M$.
Consequently each root class has at most one possible representative.
The sign is necessary since the total may lie in any position.

One implementation finds the roots of $b^{11}$ in each prime field,
lifts each root one digit at a time and uses the Chinese remainder theorem.
Another solves $y^e=b$ in each prime field, lifts by Newton iteration
and takes eleventh powers. The map $y\mapsto y^{11}$ on these root sets
has inverse $x\mapsto x^j b^m$ where $11j+em=1$, since all elements
are units. All primes in $d$ are at least seven, so the derivative at
each local root is invertible. Negation gives all roots for the other
sign because $e$ is odd. The remaining term must be $u^e+b^{11}$ or
$|u^e-b^{11}|$. The final test requires a positive exact power, the
stated height, coprime bases and the indicated divisibility by $d$.

Of the $12\,942\,575\,636$ ordered tests in
Table~\ref{tab:eleven-final}, $9\,900\,519\,416$ have $\gcd(b,d)=1$.
There are $10\,011\,118\,067$ positive-sign root classes before
the height test. There are $664\,045\,633$ positive-sign and
$663\,991\,254$ negative-sign representatives in range. The eleven
compulsory-divisor searches in Table~\ref{tab:eleven-coverage} give
$3\,965\,315\,718$ more ordered tests. Both root implementations
return empty primitive lists. A candidate for
Proposition~\ref{prop:eleventh} satisfying \eqref{eq:baker} occurs in
one of the preceding height intervals, in Table~\ref{tab:eleven-coverage},
or in Table~\ref{tab:eleven-final}. The computations exclude it in each
case. This proves the proposition.

\section{Verification of the proof}\label{sec:verification}

Use revision \texttt{r10} of the \emph{Verification supplement} at
\url{https://github.com/develancer/beal-baker-supplement}.
All paths are relative to its root. See \path{README.md} for commands,
versions and expected results. The pure septic replay needs the Git LFS
archive \path{septic/full/pure/bank.tar.zst}.

\medskip
\noindent\textbf{Theorem~\ref{thm:main} and Corollary~\ref{cor:beal}.}
The command \verb|make formal| checks \path{formal/BakerBeal.lean} with
\verb|--trust=0|. The two principal declarations are
\begin{quote}
\path{BakerBeal.pointwise_bound}\\
\path{BakerBeal.common_prime}
\end{quote}
Both take \path{BakerBeal.ProofInputs}. The guide \path{formal/README.md}
identifies the source results, mathematical inputs and arithmetic replays.
The second declaration also takes \path{PublishedExplicitBaker}, the universal
strict inequality. The checker prints their types and axiom dependencies.

\medskip
\noindent\textbf{Proposition~\ref{prop:reduction}.}
Lean derives \path{SmallHeightExhaustion} from the proof inputs.
It states the intermediate exclusions of the marked and five literal
signatures using \path{OnOriginalSignatures} with the predicates
\path{Signatures.MarkedExclusion} and \path{Five}.

\path{residualReduction_of_signature_inputs} takes the strict inequality
\(3/5<1/r+1/s+1/t\) and the negations of the two signature predicates,
each under \path{OnOriginalSignatures}. The small-height exhaustion
yields the reciprocal inequality through
\path{height_input_of_small_exhaustion} and \path{reciprocal_input_of_height}.
The guide \path{reduction/README.md} lists the published results for
the marked exclusions and the arithmetic outputs.
Use \path{reduction/envelope.py} for rational estimates and
\path{reduction/inputs/modular/cartan/levels.gp} to enumerate newforms.
For the modular sieves run \path{reduction/modular.py} with \texttt{all}.
For exact searches run \path{reduction/powers.py} with \verb|all --work DIR|.
Its \texttt{low} command checks five rows in four groups.
The commands \texttt{odd}, \texttt{fourth} and \texttt{repeated} check
one row each and \texttt{cube} checks the last two.
The driver checks fresh and resumed jobs. The \path{reduction/census.py} command
with \verb|--work DIR| reads the literal exponent-13 and exponent-14
jobs and checks their coverage and nonprimitive lists.
Add \verb|--check-cube-reference| to the \texttt{cube} command to
recompute the single-cube comparison by a separate traversal.
Both full targets include the local exclusions and partial Selmer
calculations used in the published $(3,4,5)$ classification.
Run \verb|make source-345| to check them separately.

\medskip
\noindent\textbf{Corollary~\ref{cor:numerical-census}.}
Its height input is reproduced by the \texttt{low} command above.
The reciprocal bound follows by the listed marked cases and the
published signature exclusions. The two displayed comparisons of
integer powers give the numerical coefficients.

\medskip
\noindent\textbf{Lemma~\ref{lem:dyadic-height}.}
The term \path{radical_ratio_from_120} proves \(H^3<R^5\) from
\(R>0\), \eqref{eq:baker} and \(H\ge2^{120}\).
Its finite comparison uses 71 ranges for the dyadic index
\(\lfloor\log_2(R^8)\rfloor\) when \(2^{120}\le H<2^{200}\).
\path{radical_ratio_from_200} supplies
the moment bound for \(H\ge2^{200}\). For \(R=1\) the strict
inequality has \(k=0\) and gives \(H<6/5\), contradicting
\(H\ge2^{120}\). For \(R>1\), the independent
\((120,3/5)\) check in \path{reduction/envelope.py} verifies the
primorial tail and 33 rational upper bounds for logarithmic maxima
to exclude \(\log R/\log H\le3/5\) throughout \(H\ge2^{120}\).

\medskip
\noindent\textbf{Proposition~\ref{prop:septic-all}.}
The declaration \texttt{SignedSepticExclusion} covers the equation
with three signed, nonzero, pairwise coprime bases. Lean derives it from
\texttt{SepticInputs} and checks the sign and permutation transfer and
the separability of the septic.
The full arithmetic is run by \texttt{make septic} with
\texttt{JOBS=8 WORK=DIR}. It checks the three possible factorizations,
regenerates the field census, and checks the pure and exceptional field
calculations against the supplied inputs. The pure-field disc calculation
is described below. The expected outputs and stored inputs are listed
in \path{septic/full/README.md} and its component guides.

\medskip
\noindent\textbf{Lemma~\ref{lem:pure-parameter}.}
The written proof in \path{septic/full/pure/proof.md} gives the global rank,
logarithm precision and paired-disc uniqueness arguments.
Run \path{septic/full/pure/replay.py} with \verb|--extract-only| and
\verb|--work INPUTS| to prepare the arithmetic bank. The script can
then recompute the individual stages
\verb|model|, \verb|rank-at-5|, \verb|rank-at-7|, \verb|rank-at-2|,
\verb|logarithms| and \verb|paired-discs|. Pass each name with
\verb|--stage| and use \verb|--bank INPUTS/bank| and \verb|--work DIR| with
a fresh output directory for each invocation.

\medskip
\noindent\textbf{Proposition~\ref{prop:septic}.}
The fixed-field arithmetic is run by \path{septic/check.py}.
The specialization and the character contradiction from a common
affine class are checked in Lean by \path{fixed_field_affine_exclusion}
and its supporting terms. The written descent and certified arithmetic
supply the global ideal and unit information.

\medskip
\noindent\textbf{Proposition~\ref{prop:fourth}.}
Lean uses \path{Fourth.Inputs} and the unit-base exclusion to derive
\texttt{ExcludedSignature 3 4 11}. The proof uses the modular assignment
of Section~\ref{sec:reduction}, the local tests in
Appendix~\ref{app:fourth-check}, the local-to-global argument of
Section~\ref{sec:fourth}, and the calculations run by
\path{fourth/verify.py} with \verb|--output DIR|. For a GP executable
outside \texttt{PATH}, pass \verb|--gp /absolute/path/to/gp| to
this direct command. The top-level workflow accepts \texttt{GP} or
\texttt{FOURTH\_GP}. The driver checks nine stages. Its guide records the two characteristic-five twists,
the class-group quotient and Kummer data, and the counts in the
outer conductor-\(864\) searches.

\medskip
\noindent\textbf{Proposition~\ref{prop:eleventh}.}
Lean uses \path{Eleventh.Searches} to prove the exclusion
\texttt{ExcludedSignature 3 5 11}. It checks the height and radical bounds
in the high ranges, the divisor and root logic, and domain coverage for the
high carrier searches and the lower noncoprime carrier band. Lean also
verifies five prime-product exclusions directly.
Run \verb|make eleventh-bands| with
\texttt{JOBS=8 WORK=DIR} to reproduce the searches through \(2^{201}\),
including both parts of the split at \((2^{176},2^{184}]\).
The guide \path{eleventh/README.md} gives the domain counts, the commands
for regenerating and searching the high domains by both native methods,
and the expected empty primitive lists. For the optional
elementary comparison at \((D,k)=(1,33)\), run
\path{eleventh/reference.py} with \verb|--row 1 33| to check the
\(1\,233\,929\) nonunit visits.

\medskip
The command \texttt{make audit} checks bounds and supplied count
streams in Sections~\ref{sec:reduction} and \ref{sec:eleventh},
and selected finite checks in Section~\ref{sec:septic}.
The stored high-carrier audit requires all eight final cases
of Proposition~\ref{prop:eleventh}.
Running \path{verify.py} with \verb|--arithmetic| adds the modular
assignments, both fixed-field descents, all nine fourth-power stages
and compiled controls. Use \verb|make formal| to check the prepared
mathlib installation before a long replay. The full commands are
\begin{quote}
\verb|make verify JOBS=8 WORK=.replay/full|\\
\verb|make reproduce JOBS=8 WORK=.replay/independent|
\end{quote}
The second command includes the independent Hunter enumeration. Both
use persistent work directories for resumable searches and print a
completion message after all checks succeed.
Use \verb|make regressions| to test rejection of the specified incomplete
inputs in the replay workflow.

\section*{Use of computational tools}
OpenAI Codex assisted with developing and checking arguments, writing
proof terms and arithmetic programs, and preparing the manuscript.
The supplement identifies the versions of Lean, mathlib, SageMath and
PARI/GP used for verification.

\appendix
\section{The modular assignments and the outer conductor-864 rows}\label{app:fourth-check}

For a primitive solution associated with
\(27\mathrm a1\), \(288\mathrm a1\) or its isogenous model
\(288\mathrm a2\), the unconditional calculation at \(p=11\)
of Freitas, Naskr\k{e}cki and Stoll finds only the Frey
\(j\)-values \(0\) and \(1728\). Either would force \(uv=0\).
\cite[\S7.1]{R-FNS}
To recover the fixed rows, substitute $a=u^2$ into
Tables~1 and 2 of Freitas, Naskr\k{e}cki and Stoll, with
$(a\bmod4,v\bmod8)$ at $2$ and $(a\bmod9,v\bmod3)$ at $3$.
Intersect the two lists of twists and match the target in Table~3.
Track the same Weil-pairing multiplier at both primes. In particular
$54\mathrm a1$ requires $2\mid c$, $d\in\{\pm1,\pm3\}$, and a multiplier
of square class $-2$, whereas $96\mathrm a1$ requires $3\mid c$,
$d\in\{\pm3,\pm6\}$, and a multiplier of square class $-6$.
Both classes are squares modulo $11$.
\cite[Theorems~4.1, 4.7, proof of Theorem~5.1 and Lemmas~5.2--5.3]{R-FNS}
The resulting $54\mathrm a1$ twists $-3,1$ fail the trace test at
$5,7$, respectively, and the $96\mathrm a1$ twist $6$ fails at $17$.
On the nodal axis $c=0$ at a prime $q\nmid 66$, a nonzero pair
$(u,v)$ satisfies $u^4+v^3=0$. Put $t=-u^2/v$. Then $t^2=-v$ and
$t^3=u^2$, so $t=(u/t)^2$ is a square. The untwisted cubic is
$(x+t)^2(x-2t)$. After twisting by $d$, the cubic is
$(x+dt)^2(x-2dt)$, with tangent square class $-3dt$. Its split
character is therefore $\left(\frac{-3d}{q}\right)$, and the trace on
the semisimplification of the $11$-torsion is
$\left(\frac{-3d}{q}\right)(q+1)\bmod 11$.
For every prime $5\le q\le97$,
$q\ne11$, retain a row when the twisted curve over $\mathbb F_q$
has the required trace modulo $11$ for some residue pair $(u,v)$
with $u^4+v^3$ a nonzero eleventh power, or the nodal trace matches.
The resulting list of $(E,d,i_2)$ is
\[
  (864\mathrm a1,2,2),\quad (864\mathrm b1,-6,6),\quad
  (864\mathrm b1,2,6),\quad (864\mathrm c1,2,5).
\]
Here $i_2$ is the line of Table~1. The $864\mathrm b1$ argument in Section~\ref{sec:fourth} applies to both twists because it uses the Galois set of
lines and the possible $j$-residues for trace $\pm2$ at $5$.
In these rows $(3/11)=1$ forces square Weil multiplier. In the first
row $2$ divides $u$ and $3$ divides none of the bases. In the other
rows $2,3$ divide $v$ and $v_2(v)=1$. At $11$, two curves with good
reduction and isomorphic $11$-torsion have the same ordinary or
supersingular type. Their traces agree modulo $11$, by action on
the unramified ordinary quotient or vanishing in the supersingular
case. For the nodal model the twist by $-3$ is split multiplicative
and the trace on the unramified one-dimensional quotient is $1$. Testing both axes in
the good cases and the nodal target twist $E^{(-3d)}$ gives
$11\nmid uvc$ in each fixed row. The supplement enumerates all these
residue comparisons. \cite[Tables~1--3, Theorem~4.7 and
Lemmas~5.2--5.3]{R-FNS}\cite[\S1.11, Propositions~11--12 and \S1.12]{F-Serre}

For a prime $q\nmid66$, compare traces on the two good axes
$u=0$ and $v=0$ over $\mathbb F_q$ with $a_q(E)$.
A repeated nonscalar Frobenius cannot occur on a good axis. Indeed the
order-four or order-three automorphism at $j=1728$ or $0$
acts on $F[11]$ with irreducible polynomial $X^2+1$ or $X^2+X+1$
over $\mathbb F_{11}$. The automorphism generates a quadratic algebra
whose group of units is a nonsplit Cartan of order $11^2-1=120$.
Frobenius normalizes the algebra.
If it centralizes the algebra, it belongs to its unit group and a
repeated eigenvalue forces a scalar. Otherwise it interchanges the
two eigenlines over $\overline{\mathbb F}_{11}$. It then has trace
zero and nonzero determinant, so its eigenvalues are distinct.
For a repeated eigenvalue $\ell$ let $h$ be its multiplicative
order modulo $11$. The degree of the gcd of the $11$-division
polynomial with $X^{q^h}-X$ counts fixed nonzero torsion abscissae.
It is $60$ for scalar Frobenius and $5$ in the Jordan case. If the
matrix is scalar $\ell I$ modulo $11$, expansion of its determinant
modulo $121$ gives $q\equiv\ell\operatorname{tr}-\ell^2\pmod{121}$
for an integral lift of $\ell$. Thus imposing the target trace
modulo $121$ on any matching scalar candidate is necessary.

For $(E,d)=(864\mathrm c1,2)$ at $q=577$, the computation in
\path{fourth/scalar.gp} gives
\[
\begin{array}{ccc}
  a_q(E) & \text{target fixed-abscissa degree} & \text{admissible good }j\\
  3 & 60 & 382
\end{array}
\]
It enumerates the sextic twists at $j=0$, the quartic twists at
$j=1728$ and both quadratic twists at every other $j$. For the
twisted model $y^2=x^3+Ax+B$ it requires $-B/(2d^3)$ to be a
square or zero, the trace to agree modulo $121$, and the fixed-abscissa
degree to be $60$. The target is scalar. The nodal eigenvalues
are $s,sq$ for $s=\left(\frac{-3d}{q}\right)$, so they are distinct
since $q\equiv5\pmod{11}$. Thus $c$ is a unit at $q$ and the good
model must have $j=382$ in $\mathbb F_q$.
From $j=1728v^3/c^{11}$ and $u^4+v^3=c^{11}$ we obtain
\[
 v^3=65c^{11},\qquad u^4=513c^{11}\quad\text{in }\mathbb F_{577}.
\]
The checks $65^{192}=513^{144}=1$ in $\mathbb F_{577}$ show that
$65$ is a cube and $513$ is a fourth power. Hence $c^{11}$ is both
a cube and a fourth power in the cyclic group of order $576$.
Since $\gcd(11,576)=1$, so is $c$. The two power subgroups intersect
in the subgroup of twelfth powers, giving $c^{48}=1$ modulo $577$.
Both signed sieves for this row use this congruence.

These tests give three prime
pools for $c,uv,uvc$ through $2003$. Above $2003$ admit every prime.

Write $H=\max(u^4,|v|^3,|c|^{11})$, $R=\operatorname{rad}(|uvc|)$,
$k=\omega(R)$, $r=\omega(|c|)$ and $\sigma=89/132$.
Put $C_r,U_{k-r},P_k$ equal to the products of the least indicated
numbers of primes in their respective pools. For a test height
$H\ge2^h$ set
\[
 L=\log\max(P_k,C_rU_{k-r}),\qquad
 B=\max\{h\log2,11\log C_r,(12/7)\log U_{k-r}\}.
\]
Then $\log R\ge L$ and $\log H\ge B$. For summand marks $i,j$ set
$m=i^{-1}\log(j/(i+j))+j^{-1}\log(i/(i+j))$.
Maximizing the product of the two normalized summands gives
$\log|uvc|\le m+\sigma\log H$. With $t=\log R$ and
$\lambda=1/\sigma-1$ the logarithm of Baker's upper bound divided
by $H$ is at most
\[
 \log(6/(5k!))+t+k\log t-\max\{B,(t-m)/\sigma\}.
\]
On $t\ge L$ its maximum occurs at $\max(L,m+\sigma B,k/\lambda)$.
Outward rational logarithm bounds give the following strict binary
height caps for $|u|,|v|,|c|>1$. Here $K_0$ is the first support
count excluded by the unrestricted union-pool bound and its
decreasing tail.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
$(E,d)$ & $K_0$ & $(3,4)$ & $(3,11)$ & $(4,11)$ \\
\midrule
$(864\mathrm a1,2)$  &46&355&368&369\\
$(864\mathrm b1,-6)$ &81&788&802&802\\
$(864\mathrm c1,2)$  &58&535&537&537\\
\bottomrule
\end{tabular}
\end{center}
For example, the last entry gives $|c|\le496291755936646$.
To verify the infinite tail, let $L_k$ be the log product in the
original union pool before the scalar restrictions. The averages
$L_k/k$ increase. At $K_0$ the unrestricted score is negative
and $a\le\lambda-K_0/L_{K_0}$ is positive. For the next
eligible prime $q$, successive exponentiated scores at $L_k$
have ratio at most $q^{-a}\log q$. This follows from
$(1+\log(q)/L_k)^k\le q^{k/L_k}$ and
$L_{k+1}/(k+1)\le\log q$. The two inequalities
$a\log q>1$ and $\log\log q<a\log q$ at the first next prime
propagate by monotonicity. The finite checks cover
$3\le k<K_0$ and $1\le r\le k-2$.

In the first row $1<|c|\le12536838646$. The dyadic table gives
$c\equiv v\equiv3\pmod4$, and $3\nmid c$. For all primes from
$5$ to $229$ form the possible signed residues $c$ by enumerating the
good Frey pairs and the nodal alternative as above. At scalar primes
through $2003$ require scalar action as well. A sieve through both
signs leaves only $c=-11793830797=-7\cdot1684832971$.
At the latter prime the target has trace $57804$ but the node has
trace $-1684832972$. Their difference is $8\bmod11$.
This excludes the first row.

For the last row and $1<|c|\le2^{42}$, the necessary congruences
$c\equiv9\pmod{16}$ and $c\bmod9\in\{1,4,7\}$ follow directly from
$v_2(v)=1$, $3\mid v$ and the equation. The same signed sieve gives
$670$ candidates. Factoring each and applying the nodal trace at
each of its prime divisors leaves $27$. To test a fixed one put
$D=\operatorname{rad}(|c|)$, $s=7/12$, $\tau=11\log|c|$ and
$m_c=\log D$. If $U_j'$ is the product of the first $j$ eligible
$uv$-primes outside $D$, then $R\ge D U'_{k-r}$ by coprimality,
$R\le D H^s$, and $\log H\ge\tau$. Use the same maximum calculation
with $\sigma=s$, $m=m_c$, $B=\tau$ and $L=\log(DU'_{k-r})$ for
$r+2\le k<58$. The largest upper bound for the logarithmic score
among all $27$ candidates is $-1.836735$ after rounding upwards.
This excludes the entire lower interval.

For the last row, imposing $|c|>2^{42}$ gives
$40\le k\le46$, $r\in\{5,6\}$ and $|uvc|/R<7$.
For the last inequality maximize
$m+\sigma(\log(6/(5k!))-\lambda t+k\log t)$ on $t\ge L$.
The first eligible $c$-prime is $37$, so $|c|$ is squarefree.
Its four least eligible primes are $37,67,317,347$, bounding any
single prime by $1820001$. Increasing products in this range
give $505547781$ possible magnitudes with five factors and
$12537$ with six. Testing both signs against necessary Frobenius
and congruence conditions leaves the single product
\[
 490039210732009=37\cdot67\cdot3067\cdot6761\cdot9533.
\]
At $q=3067$ the target has trace $3$ and the signed node has trace
$-3068$, a difference of $2\bmod11$. Thus the first and last rows
are excluded by Baker's strict inequality and the signed searches.
A unit base in the signed equation
gives consecutive powers of coprime nonunits, whose only possibility by
Mih\u{a}ilescu is $8,9$. The marks $4,3,11$ exclude this pair. If at
least two bases are units, summing with signs gives zero or forces the
third powered magnitude to be $2$. \cite{R-Mihailescu}

\bibliographystyle{amsplain}
\bibliography{bib/main,bib/reduction,bib/septic,bib/fourth}
\end{document}